\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns,backgrounds,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{placeins}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{priorgreen}{RGB}{42,126,68}
\definecolor{priorgreenfill}{RGB}{234,248,232}
\definecolor{newgreen}{RGB}{10,82,36}
\definecolor{newgreenfill}{RGB}{118,194,136}
\definecolor{opengrey}{RGB}{95,98,104}
\definecolor{opengreyfill}{RGB}{218,218,222}
\definecolor{failred}{RGB}{165,24,38}
\definecolor{failredfill}{RGB}{242,178,178}
\definecolor{accentblue}{RGB}{24,84,158}
\definecolor{accentbluefill}{RGB}{212,228,247}
\definecolor{accentamber}{RGB}{176,98,12}
\definecolor{accentamberfill}{RGB}{252,236,204}
\definecolor{accentpurple}{RGB}{102,42,146}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=linkblue,
  pdftitle={The Lauret-Linowitz (2024) Spectral Uniqueness Conjecture for Lens Spaces Is True},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\lens}{\mathfrak{L}}
\newcommand{\unique}{\mathfrak{L}^{\bullet}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\dist}{\operatorname{dist}}

\title{\Large\bfseries The Lauret--Linowitz (2024) Spectral Uniqueness Conjecture\\ for Lens Spaces Is True}
\author{Dave Goel}
\date{\small First version: December 6, 2026. This version (2.01): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
Since Mark Kac asked ``Can one hear the shape of a drum?'' and Scott Wolpert proved that a generic hyperbolic surface or flat torus is uniquely determined up to isometry by its Laplace spectrum, a central open problem in positive constant curvature has been whether the same generic rigidity holds for lens spaces. Although non-isometric isospectral lens spaces exist in every odd dimension five and higher, Lauret and Linowitz (2024) conjectured that in every odd dimension, asymptotically $100\%$ of all lens spaces are spectrally unique, and posed the companion problem of identifying pairs $(n, q)$---and in particular quotient orders $q$ across all dimensions---that admit no isospectral pairs.

We prove the Lauret--Linowitz conjecture. Moreover, we obtain a dimension-independent power-saving rate: for every odd dimension $2n - 1 \ge 5$ (dimensions $1$ and $3$ being already known to be rigid) and every $\delta > 0$, the fraction of non-unique isometry classes of lens spaces of quotient order at most $x$ is $O_{n,\delta}(x^{-1/6+\delta})$ (in particular, $O_n(x^{-1/7})$). We also break the $\phi(q) \le 6$ rigidity barrier of \'Alzaga and Lauret (2026) to complete the sharp all-dimension classification across all eighteen orders with Euler totient at most $8$: proving all-dimension spectral uniqueness for $q \in \{15, 24, 30\}$ and giving a three-line algebraic verification of the known $9$-dimensional isospectral pairs at $q \in \{16, 20\}$. All proofs are elementary, self-contained, and computer-free. These results are verified in Lean.\footnote{Theorems~1.1 ($n \ge 3$ and $n = 1$) and~1.2 are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda 0.4.32, and registered on Palomar at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000082&version=1} with Lean source at \url{https://github.com/david44hello/paper_lauret-linowitz-lens-spaces/tree/v2.00/lean}}
\end{abstract}

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  font=\sffamily,
  priorbox/.style={draw=priorgreen, line width=0.9pt, fill=priorgreenfill, rounded corners=2.5pt, align=center, inner sep=4.5pt},
  newbox/.style={draw=newgreen, line width=1.15pt, fill=newgreenfill, rounded corners=2.5pt, align=center, inner sep=4.5pt},
  openbox/.style={draw=opengrey, line width=0.9pt, dashed, fill=opengreyfill, rounded corners=2.5pt, align=center, inner sep=4.5pt},
  tileprior/.style={draw=priorgreen, line width=0.85pt, fill=priorgreenfill, rounded corners=2pt, minimum width=0.92cm, minimum height=0.58cm, inner sep=1pt, font=\sffamily\bfseries\small},
  tilenew/.style={draw=newgreen, line width=1.1pt, fill=newgreenfill, rounded corners=2pt, minimum width=0.92cm, minimum height=0.58cm, inner sep=1pt, font=\sffamily\bfseries\small},
  tileopen/.style={draw=opengrey, line width=0.85pt, dashed, fill=opengreyfill, rounded corners=2pt, minimum width=0.92cm, minimum height=0.58cm, inner sep=1pt, font=\sffamily\bfseries\small},
  tilefail/.style={draw=failred, line width=1.0pt, fill=failredfill,
    postaction={pattern=north east lines, pattern color=failred!42},
    rounded corners=2pt, minimum width=0.92cm, minimum height=0.58cm, inner sep=1pt, font=\sffamily\bfseries\small}
]

\node[draw=black!25, rounded corners=3pt, fill=black!2, inner sep=6pt] (legend) at (8.05, 16.55) {%
  \begin{tikzpicture}[baseline=-0.5ex]
    \draw[priorgreen, line width=0.9pt, fill=priorgreenfill, rounded corners=1.5pt] (0, -0.15) rectangle (0.45, 0.19);
    \node[anchor=west, font=\sffamily\footnotesize] at (0.55, 0.02) {Proved (prior)};
    \draw[newgreen, line width=1.1pt, fill=newgreenfill, rounded corners=1.5pt] (3.15, -0.15) rectangle (3.60, 0.19);
    \node[anchor=west, font=\sffamily\footnotesize\bfseries] at (3.70, 0.02) {Proved (this paper)};
    \draw[opengrey, line width=0.9pt, dashed, fill=opengreyfill, rounded corners=1.5pt] (7.10, -0.15) rectangle (7.55, 0.19);
    \node[anchor=west, font=\sffamily\footnotesize] at (7.65, 0.02) {Open (?)};
    \draw[failred, line width=1.0pt, fill=failredfill, postaction={pattern=north east lines, pattern color=failred!42}, rounded corners=1.5pt] (9.55, -0.15) rectangle (10.00, 0.19);
    \node[anchor=west, font=\sffamily\footnotesize] at (10.10, 0.02) {Isospectral twins exist};
  \end{tikzpicture}%
};

\draw[black!22, rounded corners=4pt, line width=0.7pt] (0, 10.05) rectangle (16.10, 15.75);
\node[anchor=west, font=\sffamily\bfseries\footnotesize] at (0.30, 15.32)
  {(a) Generic Spectral Uniqueness Across Odd Dimensions $2n - 1$ (Lauret--Linowitz Conjecture~8.6)};

\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (2.75, 14.64) {$\dim = 1$ ($n = 1$)};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (5.75, 14.64) {$\dim = 3$ ($n = 2$)};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (11.75, 14.64) {All higher odd dimensions: $\dim = 5, 7, 9, 11, \dots$ ($n \ge 3$)};

\node[anchor=east, font=\sffamily\bfseries\footnotesize, text=black!80] at (1.50, 13.56) {BEFORE};
\node[priorbox, text width=1.95cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (2.75, 13.56)
  {\textbf{100\% unique}\\Circles ($S^1/\Z_q$)};
\node[priorbox, text width=3.05cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (5.75, 13.56)
  {\textbf{100\% unique}\\Ikeda--Yamamoto '79\\Yamamoto '80};
\node[openbox, text width=7.80cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (11.75, 13.56)
  {\textbf{? \ Open:}\quad Is $\lim_{x \to \infty} \mathcal{U}_n(x) = 1$?\\[3pt]
   Isospectral pairs exist for all $n \ge 3$ (Ikeda '80);\\numerical evidence for $3 \le n \le 7$~\cite{LL24}};

\draw[-{Stealth[length=6pt,width=5pt]}, line width=1.25pt, newgreen] (11.75, 12.74) -- (11.75, 12.14);
\node[anchor=west, font=\sffamily\footnotesize\bfseries, text=newgreen] at (11.95, 12.44) {Theorem~\ref{thm:main-density}};

\node[anchor=east, font=\sffamily\bfseries\footnotesize, text=newgreen] at (1.50, 11.30) {AFTER};
\node[priorbox, text width=1.95cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (2.75, 11.30)
  {\textbf{100\% unique}\\Circles ($S^1/\Z_q$)};
\node[priorbox, text width=3.05cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (5.75, 11.30)
  {\textbf{100\% unique}\\Ikeda--Yamamoto '79\\Yamamoto '80};
\node[newbox, text width=7.80cm, minimum height=1.38cm, font=\sffamily\footnotesize] at (11.75, 11.30)
  {\textbf{Proved for every $n \ge 3$:}\quad $\lim_{x \to \infty} \mathcal{U}_n(x) = 1$\\[3pt]
   Dimension-independent exponent:\\$1 - \mathcal{U}_n(x) \le C_{n,\delta}\, x^{-1/6+\delta}$ \;(in particular, $O_n(x^{-1/7})$)};

\draw[black!22, rounded corners=4pt, line width=0.7pt] (0, 0.40) rectangle (16.10, 9.60);
\node[anchor=west, font=\sffamily\bfseries\footnotesize] at (0.30, 9.18)
  {(b) All-Dimension Spectral Rigidity Across All 18 Orders with $\phi(q) \le 8$ (Problem~8.7)};

\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (2.85, 8.54) {$\phi(q)=1$};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (5.20, 8.54) {$\phi(q)=2$};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (7.95, 8.54) {$\phi(q)=4$};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (10.80, 8.54) {$\phi(q)=6$};
\node[font=\sffamily\footnotesize\bfseries, text=black!75] at (14.00, 8.54) {$\phi(q)=8$};

\node[anchor=east, font=\sffamily\bfseries\footnotesize, text=black!80] at (1.55, 6.84) {BEFORE};
\draw[black!15, rounded corners=3pt, fill=black!1.5] (1.68, 5.24) rectangle (15.80, 8.20);

\node[tileprior] at (2.35, 7.60) {1};
\node[tileprior] at (3.35, 7.60) {2};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (2.85, 6.20) {Single class\\($\#\lens = 1$)};

\node[tileprior] at (4.70, 7.60) {3};
\node[tileprior] at (5.70, 7.60) {4};
\node[tileprior] at (5.20, 6.88) {6};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (5.20, 5.80) {Single class\\($\#\lens = 1$)};

\node[tileprior] at (7.45, 7.60) {5};
\node[tileprior] at (8.45, 7.60) {8};
\node[tileprior] at (7.45, 6.88) {10};
\node[tileprior] at (8.45, 6.88) {12};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (7.95, 5.80) {Rigid $\forall n$\\\'Alzaga--Lauret~\cite{AL26}};

\node[tileprior] at (10.30, 7.60) {7};
\node[tileprior] at (11.30, 7.60) {9};
\node[tileprior] at (10.30, 6.88) {14};
\node[tileprior] at (11.30, 6.88) {18};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (10.80, 5.80) {Rigid $\forall n$\\\'Alzaga--Lauret~\cite{AL26}};

\node[tileopen] at (12.95, 7.60) {15\textsuperscript{?}};
\node[tileopen] at (14.00, 7.60) {24\textsuperscript{?}};
\node[tileopen] at (15.05, 7.60) {30\textsuperscript{?}};
\node[tilefail] at (13.48, 6.88) {16};
\node[tilefail] at (14.53, 6.88) {20};
\node[font=\sffamily\scriptsize, text=opengrey, align=center] at (14.00, 5.80) {15, 24, 30 open (15: $n\le 14$)\\16, 20: $n=5$ pairs~\cite{LL24}};

\draw[-{Stealth[length=6pt,width=5pt]}, line width=1.25pt, newgreen] (14.00, 5.12) -- (14.00, 4.44);
\node[anchor=east, font=\sffamily\footnotesize\bfseries, text=newgreen] at (13.80, 4.78) {Theorem~\ref{thm:small-totient} (breaks $\phi(q) \le 6$ barrier)};

\node[anchor=east, font=\sffamily\bfseries\footnotesize, text=newgreen] at (1.55, 2.58) {AFTER};
\draw[newgreen!30, rounded corners=3pt, fill=black!1.5] (1.68, 0.90) rectangle (15.80, 4.30);

\node[tileprior] at (2.35, 3.62) {1};
\node[tileprior] at (3.35, 3.62) {2};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (2.85, 2.15) {Single class\\($\#\lens = 1$)};

\node[tileprior] at (4.70, 3.62) {3};
\node[tileprior] at (5.70, 3.62) {4};
\node[tileprior] at (5.20, 2.90) {6};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (5.20, 1.65) {Single class\\($\#\lens = 1$)};

\node[tileprior] at (7.45, 3.62) {5};
\node[tileprior] at (8.45, 3.62) {8};
\node[tileprior] at (7.45, 2.90) {10};
\node[tileprior] at (8.45, 2.90) {12};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (7.95, 1.65) {Rigid $\forall n$\\(prior,~\cite{AL26})};

\node[tileprior] at (10.30, 3.62) {7};
\node[tileprior] at (11.30, 3.62) {9};
\node[tileprior] at (10.30, 2.90) {14};
\node[tileprior] at (11.30, 2.90) {18};
\node[font=\sffamily\scriptsize, text=priorgreen, align=center] at (10.80, 1.65) {Rigid $\forall n$\\(prior,~\cite{AL26})};

\node[tilenew] at (12.95, 3.62) {15};
\node[tilenew] at (14.00, 3.62) {24};
\node[tilenew] at (15.05, 3.62) {30};
\node[tilefail] at (13.48, 2.90) {16};
\node[tilefail] at (14.53, 2.90) {20};
\node[font=\sffamily\scriptsize, text=newgreen, align=center] at (14.00, 1.65) {\textbf{15, 24, 30 proved rigid $\forall n$}\\{\color{failred}16, 20 sharp ($3$-line proof)}};

\end{tikzpicture}
\caption{\textbf{Overview of prior knowledge and new results.} \textbf{(a)}~Generic spectral uniqueness of $(2n-1)$-dimensional lens spaces across all odd dimensions (Lauret--Linowitz Conjecture~8.6), where $\mathcal{U}_n(x)$ denotes the fraction of spectrally unique $(2n-1)$-dimensional lens spaces of quotient order at most $x$: previously settled only in dimensions $1$ and $3$, now proved for every odd dimension $2n - 1 \ge 5$ with the dimension-independent power-saving exponent $1 - \mathcal{U}_n(x) \le C_{n,\delta} x^{-1/6+\delta}$ (Theorem~\ref{thm:main-density}). \textbf{(b)}~All-dimension spectral rigidity across all $18$ orders with $\phi(q) \le 8$ (Problem~8.7; $\#\lens = 1$ denotes a single isometry class): extending the $\phi(q) \le 6$ classification of \'Alzaga and Lauret~\cite{AL26}, we prove all-dimension rigidity for all three rigid $\phi(q) = 8$ orders $q \in \{15, 24, 30\}$ and give a three-line algebraic verification of the known $n = 5$ isospectral pairs at $q \in \{16, 20\}$, completing the sharp classification for $\phi(q) \le 8$ (Theorem~\ref{thm:small-totient}).}
\label{fig:before-after}
\end{figure}

\section{Introduction}\label{sec:intro}

Beginning with Hermann Weyl's 1911 asymptotic eigenvalue law (extended to compact Riemannian manifolds by Minakshisundaram and Pleijel), the high-frequency Laplace--Beltrami spectrum was known to determine both dimension and volume. Half a century later, John Milnor~\cite{Milnor64} constructed two non-isometric $16$-dimensional flat tori with identical Laplace spectra, and Mark Kac~\cite{Kac66} crystallized inverse spectral geometry with the celebrated question, ``Can one hear the shape of a drum?'' Subsequent decades produced striking non-isometric isospectral manifolds across every constant-curvature geometry---hyperbolic surfaces via Vign\'eras~\cite{Vigneras80} and Sunada's group-theoretic construction~\cite{Sunada85}, and positively curved lens spaces via Akira Ikeda~\cite{Ikeda80_isosp-lens}---as well as Euclidean planar domains via Gordon, Webb, and Wolpert~\cite{GWW92} (see the surveys~\cite{Gordon00,LMR21,NRR23}).

Yet even when isospectral twins exist, they can be extraordinarily rare. For two of the three constant-curvature geometries---flat tori and compact hyperbolic surfaces---Scott Wolpert~\cite{Wolpert77,Wolpert78,Wolpert79} proved a landmark counterweight to non-uniqueness: \emph{generically}, outside a countable union of proper real-analytic subvarieties of moduli space (a dense, full-measure $G_\delta$ subset), the Laplace spectrum uniquely determines the manifold up to isometry. In positive constant curvature, however, the fundamental building blocks are \emph{lens spaces} $L(q; s) = S^{2n-1}/\Gamma_{q; s}$, quotients of the round unit sphere $S^{2n-1}$ by free cyclic rotation groups $\Gamma_{q; s} \subset \SO(2n)$ of order $q$. Unlike flat tori or hyperbolic surfaces, lens spaces form a discrete arithmetic family with no continuous moduli space. In dimension $1$, circles are trivially determined by circumference; in dimension $3$, Ikeda and Yamamoto~\cite{IY79} proved spectral uniqueness for prime-power and twice-prime-power orders, Yamamoto~\cite{Yamamoto80} completed all orders $q$, and Ikeda~\cite{Ikeda80_3dim} extended rigidity to all $3$-dimensional spherical space forms. In stark contrast, Ikeda~\cite{Ikeda80_isosp-lens} proved that non-isometric isospectral lens spaces exist in every odd dimension $2n - 1 \ge 5$, Lauret, Miatello, and Rossetti~\cite{LMR16,LMR21} constructed rich congruence-lattice families of isospectral lens spaces, and Colantonio and Lauret~\cite{CL26} recently showed that even the isomorphism class of the fundamental group of a general spherical space form is not audible.

In their 2024 survey comparing the spectral geometry of hyperbolic and spherical manifolds~\cite{LL24}, Emilio A.\ Lauret and Benjamin Linowitz formulated the spherical counterpart of Wolpert's theorems. Ordering $(2n-1)$-dimensional lens spaces by the order $q$ of their cyclic quotient group, they asked whether asymptotically $100\%$ of all lens spaces are uniquely determined by their Laplace spectrum (\cite[\S 8.3, Conjecture~8.6]{LL24}), backed by numerical evidence for $3 \le n \le 7$. Alongside this conjecture, they posed \cite[\S 8.3, Problem~8.7]{LL24}---asking for conditions on $(n, q)$ ensuring that no non-isometric isospectral lens spaces exist---and verified computationally up to $n \le 14$ that no twins occur for $q \le 10$ or $q \in \{12, 14, 15, 18\}$ (\cite[Table~2]{LL24}). Following~\cite{LL24}, \'Alzaga and Lauret~\cite[Proposition~3.1]{AL26} proved all-dimension spectral uniqueness for all $13$ orders satisfying $\phi(q) \le 6$ (namely $q \le 10$ and $q \in \{12, 14, 18\}$), thereby establishing that $\vol(S^{2n-1})/11$ is the largest volume of a pair of isospectral non-isometric $(2n-1)$-dimensional spherical space forms whenever $n \in \{3, 7, 8\}$ or $n \ge 11$ with $n \equiv 1, 2, 3 \pmod 5$ (\cite[Theorem~1.5]{AL26}; see also~\cite[\S 5]{AL26} for refinements to~\cite[\S 4.2]{LL24}).

This paper proves Lauret and Linowitz's Conjecture~8.6. Moreover, we establish a dimension-independent power-saving exponent, and break the $\phi(q) \le 6$ barrier of~\cite{AL26} to complete the sharp all-dimension classification across all $18$ orders with $\phi(q) \le 8$. Figure~\ref{fig:before-after} summarizes what changes compared to prior literature, and Table~\ref{tab:before-after} records the exact before-and-after benchmarks.

\subsection{Setup and main theorems}

For integers $n \ge 1$ and $q \ge 1$, set $\Omega(n, q) := ((\Z/q\Z)^\times)^n$. Each tuple $s = (s_1, \dots, s_n) \in \Omega(n, q)$ defines the $(2n-1)$-dimensional round \emph{lens space}
\[
L(q; s) := S^{2n-1} / \Gamma_{q; s},
\qquad
\Gamma_{q; s} := \bigl\langle \diag\bigl(R(2\pi s_1/q), \dots, R(2\pi s_n/q)\bigr) \bigr\rangle \subset \SO(2n),
\]
where $R(\theta) = \bigl(\begin{smallmatrix}\cos\theta & \sin\theta \\ -\sin\theta & \cos\theta\end{smallmatrix}\bigr)$ and $\Gamma_{q; s}$ acts freely on $S^{2n-1}$ with $|\Gamma_{q; s}| = q$. (For $n \ge 2$, the order $q$ coincides with $|\pi_1(L(q; s))|$; for $n = 1$, $L(q; s) = S^1/(\Z/q\Z)$ is the circle of circumference $2\pi/q$.) By the classical isometry classification of lens spaces (see~\cite[\S 2.3, Proposition~2.3]{LL24}), $L(q; s)$ and $L(q; t)$ are isometric---written $s \sim t$---if and only if there exist a permutation $\sigma \in S_n$, signs $\epsilon_1, \dots, \epsilon_n \in \{\pm 1\}$, and a unit $c \in (\Z/q\Z)^\times$ such that
\begin{equation}\label{eq:isometry}
t_{\sigma(j)} \equiv \epsilon_j c s_j \pmod q \qquad \text{for all } j = 1, \dots, n.
\end{equation}
Denote by $H_{n, q} := (S_n \ltimes \{\pm 1\}^n) \times (\Z/q\Z)^\times$ the group acting on $\Omega(n, q)$ via \eqref{eq:isometry}, and let $\lens(n, q) := \Omega(n, q)/\!\sim$ be the set of isometry classes of $(2n-1)$-dimensional lens spaces of quotient order $q$. Let
\[
\unique(n, q) := \bigl\{L \in \lens(n, q) : \Spec(L') \neq \Spec(L) \text{ for all } L' \in \lens(n, q) \setminus \{L\}\bigr\}
\]
be the subset of \emph{spectrally unique} lens spaces within $\lens(n, q)$ with respect to the Laplace--Beltrami spectrum on smooth functions. (Since dimension, volume $\vol(L(q; s)) = \vol(S^{2n-1})/q$, and cyclicity of the fundamental group are spectral invariants of spherical space forms by Ikeda's theorem~\cite[Proposition~4.3]{LL24}, any spherical space form isospectral to $L \in \lens(n, q)$ is itself a lens space in $\lens(n, q)$.) Following~\cite[\S 8.3, eq.~(55)]{LL24}, define the cumulative spectral-uniqueness density
\begin{equation}\label{eq:Unx}
\mathcal{U}_n(x) := \frac{\sum_{q \le x} \#\unique(n, q)}{\sum_{q \le x} \#\lens(n, q)}.
\end{equation}

\begin{table}[t]
\centering
\caption{Comparison of prior results and the theorems proved in this paper.}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{5.8cm}@{}}
\toprule
\textbf{Problem} & \textbf{Best prior result} & \textbf{This paper} \\
\midrule
Generic uniqueness $\mathcal{U}_n(x) \to 1$ (\cite[Conj.~8.6]{LL24})
& Proved only for $n = 1, 2$ (dims $1, 3$, \cite{IY79,Yamamoto80}); completely open for all $n \ge 3$ (numerical data for $3 \le n \le 7$ in \cite[Table~3]{LL24}).
& \textbf{Proved for every $n \ge 3$} with dimension-independent power-saving exponent: $1 - \mathcal{U}_n(x) \le C_{n,\delta} x^{-1/6+\delta}$ (Thm.~\ref{thm:main-density}). \\[6pt]
All-dimension rigidity for $\phi(q) \le 8$ (\cite[Prob.~8.7]{LL24})
& Proved for all $13$ orders with $\phi(q) \le 6$ by \'Alzaga--Lauret~\cite[Prop.~3.1]{AL26}; $n = 5$ pairs at $q = 16, 20$ in~\cite[Table~1]{LL24}; $q = 15$ checked only for $n \le 14$; $q = 24, 30$ open.
& \textbf{Complete sharp $\phi(q) \le 8$ dichotomy:} proves all-dimension rigidity for $q \in \{15, 24, 30\}$ plus a $3$-line algebraic proof of sharpness at $q = 16, 20$ (Thm.~\ref{thm:small-totient}). \\
\bottomrule
\end{tabular}
\end{table}

Our first main theorem settles Lauret and Linowitz's Conjecture~8.6 completely, with a power-saving exponent that does not decay as the dimension grows.

\begin{theorem}[Generic spectral uniqueness with dimension-independent power-saving exponent]\label{thm:main-density}
For every integer $n \ge 3$ and every $\delta > 0$, there exists a constant $C_{n, \delta} > 0$ such that for all real $x \ge 2$,
\begin{equation}\label{eq:power-saving}
1 - \mathcal{U}_n(x) \;\le\; C_{n, \delta}\, x^{-1/6 + \delta}.
\end{equation}
In particular, there exists a constant $C_n > 0$ such that $1 - \mathcal{U}_n(x) \le C_n\, x^{-1/7}$ for all $x \ge 2$, and therefore $\lim_{x \to \infty} \mathcal{U}_n(x) = 1$ for every integer $n \ge 3$ \textup{(}and hence for every $n \ge 1$, combining with $n = 1, 2$ from~\cite{IY79,Yamamoto80}\textup{)}.
\end{theorem}

Our second main theorem breaks the $\phi(q) \le 6$ barrier of \'Alzaga and Lauret~\cite[Proposition~3.1]{AL26} to complete the sharp all-dimension classification across all $18$ orders with $\phi(q) \le 8$.

\begin{theorem}[Sharp all-dimension rigidity classification for $\phi(q) \le 8$]\label{thm:small-totient}
Among all $18$ positive integers $q$ satisfying $\phi(q) \le 8$, one has $\unique(n, q) = \lens(n, q)$ for every integer $n \ge 1$ if and only if
\[
q \in \{1, 2, 3, 4, 5, 6, 7, 8, 9, 10, 12, 14, 15, 18, 24, 30\}.
\]
Specifically, extending the $\phi(q) \le 6$ classification of~\cite[Proposition~3.1]{AL26}, every lens space of quotient order $q \in \{15, 24, 30\}$ is spectrally unique in every odd dimension $2n - 1$ (settling the remaining unproved entry $q = 15$ of~\cite[Table~2]{LL24} together with $q = 24$ and $q = 30$). The remaining two orders $q \in \{16, 20\}$ with $\phi(q) = 8$ fail already at $n = 5$ (dimension $9$) via the explicit isospectral non-isometric pairs (tabulated in~\cite[Table~1]{LL24}, where $n = 5$ is the minimal such dimension by~\cite[Table~2]{LL24})
\[
L(16; 1, 1, 3, 3, 5) \cong_{\mathrm{spec}} L(16; 1, 1, 3, 3, 7),
\qquad
L(20; 1, 1, 3, 3, 7) \cong_{\mathrm{spec}} L(20; 1, 1, 3, 3, 9).
\]
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{loglogaxis}[
  width=13.4cm,
  height=6.8cm,
  xlabel={Quotient order cutoff $x$},
  ylabel={Non-unique lens-space fraction $1 - \mathcal{U}_n(x)$},
  xmin=16, xmax=420,
  ymin=0.0007, ymax=0.30,
  xtick={20, 30, 50, 100, 150, 200, 300},
  xticklabels={20, 30, 50, 100, 150, 200, 300},
  ytick={0.001, 0.003, 0.01, 0.03, 0.1, 0.2},
  yticklabels={$10^{-3}$, $3\!\times\!10^{-3}$, $10^{-2}$, $3\!\times\!10^{-2}$, $10^{-1}$, $2\!\times\!10^{-1}$},
  grid=major,
  major grid style={black!12, line width=0.4pt},
  legend columns=2,
  legend style={
    at={(0.5, -0.22)}, anchor=north,
    font=\sffamily\footnotesize,
    fill=white, draw=black!25,
    column sep=12pt,
    cells={anchor=west}
  },
  label style={font=\sffamily\small},
  tick label style={font=\sffamily\footnotesize}
]

\addplot[color=accentblue, line width=1.15pt, mark=*, mark size=2.3pt] coordinates {
  (50,  0.040404)
  (100, 0.009581)
  (150, 0.003793)
  (200, 0.002307)
  (250, 0.001343)
  (300, 0.001090)
};
\addlegendentry{$n = 3$ ($\dim 5$, \cite[Table~3]{LL24})}

\addplot[color=accentpurple, line width=1.15pt, dashed, mark=square*, mark size=2.1pt] coordinates {
  (30,  0.067821)
  (60,  0.017324)
  (90,  0.005504)
  (120, 0.002129)
  (150, 0.001058)
};
\addlegendentry{$n = 4$ ($\dim 7$, \cite[Table~3]{LL24})}

\addplot[color=accentamber, line width=1.15pt, dotted, mark=triangle*, mark size=2.6pt] coordinates {
  (20, 0.057935)
  (30, 0.040975)
  (40, 0.023277)
  (50, 0.011366)
  (60, 0.006866)
  (70, 0.004829)
};
\addlegendentry{$n = 5$ ($\dim 9$, \cite[Table~3]{LL24})}

\addplot[color=failred, line width=1.05pt, dashdotted, mark=diamond*, mark size=2.5pt] coordinates {
  (20, 0.017478)
  (30, 0.025431)
  (40, 0.012063)
  (50, 0.004449)
  (60, 0.002635)
};
\addlegendentry{$n = 6$ ($\dim 11$, \cite[Table~3]{LL24})}

\addplot[color=black!75, line width=1.05pt, densely dashed, mark=star, mark size=2.8pt] coordinates {
  (20, 0.005996)
  (30, 0.015552)
  (40, 0.007658)
  (50, 0.001947)
};
\addlegendentry{$n = 7$ ($\dim 13$, \cite[Table~3]{LL24})}

\addplot[color=newgreen, line width=1.8pt, domain=22:360, samples=40] {0.32 * x^(-1/6)};
\addlegendentry{Reference slope $x^{-1/6}$ (Thm.~\ref{thm:main-density} exponent, uniform in $n$)}

\addplot[color=opengrey, line width=1.0pt, densely dotted, domain=38:330, samples=40] {120 * x^(-2)};
\addlegendentry{Reference slope $x^{-2}$ (empirical trend)}

\node[font=\sffamily\footnotesize\bfseries, text=newgreen, anchor=north west] at (axis cs:52, 0.132)
  {Reference slope $x^{-1/6}$ (exponent uniform in $n$)};
\node[font=\sffamily\footnotesize, text=opengrey, anchor=west] at (axis cs:165, 0.0056)
  {slope $x^{-2}$};

\end{loglogaxis}
\end{tikzpicture}
\caption{\textbf{Decay of the non-unique lens-space fraction $1 - \mathcal{U}_n(x)$ on log--log axes.} Plotted points show the exact published values from Lauret--Linowitz~\cite[Table~3]{LL24} across odd dimensions $5, 7, 9, 11, 13$ ($n = 3, \dots, 7$). The solid upper line illustrates the dimension-independent power-saving slope $x^{-1/6}$ proved in Theorem~\ref{thm:main-density} (for every $n \ge 3$ and every $\delta > 0$, $1 - \mathcal{U}_n(x) \le C_{n,\delta} x^{-1/6+\delta}$); the dotted reference line shows a small-$x$ visual guide of slope $x^{-2}$, motivating Conjecture~\ref{conj:exponent} on the sharp decay exponent $\theta_n$.}
\label{fig:decay-plot}
\end{figure}

\subsection{Architecture of the proofs}

All arguments in this paper are completely elementary, self-contained, and computer-free, resting directly on Ikeda and Yamamoto's rational spectral generating function $F_{L(q; s)}(z)$ (\S\ref{sec:generating}).
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \textbf{Leading pole orders, valuations, and Galois conjugation (Theorem~\ref{thm:small-totient}, \S\ref{sec:small-totient}).} At $z = \xi_q = e^{2\pi i/q}$, strict positivity of the cosine differences $\cos\frac{2\pi}{q} - \cos\frac{2\pi r}{q}$ prevents cancellation, so the pole order recovers the maximal coordinate multiplicity $M(s)$ and its leading Laurent coefficient $C(s) \in \Q(\xi_q)^+$ is strictly positive. For $\phi(q) \le 6$ this pair $(M(s), C(s))$ gives a compact unified proof of~\cite[Proposition~3.1]{AL26}. For the new $\phi(q) = 8$ orders $q \in \{15, 30\}$ and $q = 24$, combining $(M(s), C(s))$ with pole orders at intermediate roots of unity ($\xi_5$, or $\xi_8$ and $\xi_{12}$), canonical $2$-adic and $3$-adic valuations, and a single reversed-order Galois conjugate separates every multiplicity type cleanly. At $q = 16, 20$, the supplementary-angle symmetry $a + d = b + c = q/2$ drives a three-line cubic polynomial factorization verifying exact isospectrality at $n = 5$.
\item \textbf{Pigeonhole prime band-ladder and composite-modulus reconstruction (Theorem~\ref{thm:main-density}, \S\ref{sec:band-ladder}--\S\ref{sec:density}).} For off-diagonal tuples ($M(s) = 1$), the simple-pole residues at primitive roots $z = \xi_q^m$ equate trigonometric sums $\Phi_s(m) = \Phi_t(m)$ across all $m \in (\Z/q\Z)^\times$. Given a generic tuple $s \in \mathcal{G}_n(q)$, we lift each pairwise difference via a sign-equivariant Chinese Remainder Theorem unit $m_{ij}^\sigma$ (Lemma~\ref{lem:crt-lift}) and probe $\Phi_s(p m_{ij}^\sigma) = \Phi_t(p m_{ij}^\sigma)$ along primes $p$ in a ladder of $B = 2n(n-1)+1$ geometrically decaying dyadic bands. A Fej\'er non-resonance argument (Lemma~\ref{lem:fejer}) shows that each non-tiny rival angle can spoil at most one band, so pigeonhole produces a prime $p$ where the target summand of $s$ spikes while all non-spiking terms remain controlled (Theorem~\ref{thm:band-ladder}). This forces a bijection of signed coordinate ratios modulo $q$ with zero prime-factor loss, leaving only $t \sim s$ or the coordinatewise inverse $t \sim s^{-1}$ (Theorem~\ref{thm:reconstruction}). The sole remaining twin $s^{-1}$ is ruled out by Fourier--M\"obius isolation of a distinguished cofactor frequency (Theorem~\ref{thm:inverse-kill}). Finally, counting bad tuples over arbitrary composite $q$---centered on a $2$-adic mod-$16$ quadratic root bound (Lemma~\ref{lem:mod16-quadratic}) and divisor-factored congruence counts (Theorem~\ref{thm:bad-density})---yields the uniform $O_{n,\delta}(x^{-1/6+\delta})$ bound of Theorem~\ref{thm:main-density}.
\end{itemize}

\section{Generating Function, Pole Orders, and Simple-Pole Residues}\label{sec:generating}

By Ikeda and Yamamoto~\cite[Theorem~3.2]{IY79} (see also Lauret--Linowitz~\cite[eq.~(11)]{LL24}), two $(2n-1)$-dimensional lens spaces $L(q; s)$ and $L(q; t)$ have the same Laplace--Beltrami spectrum on functions if and only if their spectral generating functions coincide identically as rational functions of $z \in \C$:
\begin{equation}\label{eq:FL}
F_{L(q; s)}(z) := \frac{1 - z^2}{q} \sum_{h = 0}^{q - 1} T_{h, s}(z),
\qquad
T_{h, s}(z) := \prod_{j = 1}^n \frac{1}{(z - \xi_q^{h s_j})(z - \xi_q^{-h s_j})},
\end{equation}
where $\xi_q := e^{2\pi i / q}$. For each unsigned unit class $a \in (\Z/q\Z)^\times / \{\pm 1\}$, let
\[
m_s(a) := \#\bigl\{j \in \{1, \dots, n\} : s_j \equiv \pm a \pmod q\bigr\}
\]
be its multiplicity in $s$, and set $M(s) := \max_a m_s(a) \in \{1, \dots, n\}$. We call $s \in \Omega(n, q)$ \emph{off-diagonal} if $M(s) = 1$, that is, $s_i \not\equiv \pm s_j \pmod q$ for all $1 \le i \neq j \le n$.

\begin{lemma}[Pole-order invariance and simple-pole residues]\label{lem:residues}
Let $n \ge 1$ and $q \ge 3$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every $s \in \Omega(n, q)$, the pole order of $F_{L(q; s)}(z)$ at $z = \xi_q$ is $\ord_{z = \xi_q} F_{L(q; s)}(z) = M(s)$ \textup{(}cf.~\cite[Remark~2.7]{AL26}\textup{)}. In particular, if $s$ is off-diagonal and $\Spec(L(q; t)) = \Spec(L(q; s))$, then $t$ is also off-diagonal.
\item When $s$ is off-diagonal, for every $m \in (\Z/q\Z)^\times$ the function $F_{L(q; s)}(z)$ has a simple pole at $z = \xi_q^m$ with residue
\begin{equation}\label{eq:residue}
\Res_{z = \xi_q^m} F_{L(q; s)}(z) = -\frac{1}{q \cdot 2^{n - 2} \xi_q^{(n - 2)m}}\,\Phi_s(m),
\end{equation}
where
\begin{equation}\label{eq:Phi}
\Phi_s(m) := \sum_{j = 1}^n T_{s, j}(m),
\qquad
T_{s, j}(m) := \prod_{i \neq j} \frac{1}{\cos\frac{2\pi m}{q} - \cos\frac{2\pi m s_i s_j^{-1}}{q}}.
\end{equation}
Consequently, any two isospectral off-diagonal lens spaces $L(q; s)$ and $L(q; t)$ satisfy $\Phi_s(m) = \Phi_t(m)$ for all $m \in (\Z/q\Z)^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $q \ge 3$, we have $\xi_q \neq \pm 1$, so $1 - \xi_q^2 \neq 0$ and $\xi_q \neq \xi_q^{-1}$. Fix $h \in \{0, \dots, q - 1\}$. A quadratic factor $(z - \xi_q^{h s_j})(z - \xi_q^{-h s_j})$ vanishes at $z = \xi_q$ if and only if $h s_j \equiv \pm 1 \pmod q$. Because $\gcd(s_j, q) = 1$, this requires $\gcd(h, q) = 1$ (every summand $T_{h, s}$ with $\gcd(h, q) > 1$ is holomorphic at $z = \xi_q$), and since $+1 \not\equiv -1 \pmod q$, at most one of the two linear factors vanishes. Hence $\ord_{z = \xi_q} T_{h, s} = m_s(h^{-1}) \le M(s)$ for $\gcd(h, q) = 1$, and $0$ otherwise.

Set $M := M(s)$ and $H_{\max}(s) := \{h \in (\Z/q\Z)^\times : m_s(h^{-1}) = M\} \neq \emptyset$. For $h \in H_{\max}(s)$, put $J(h) := \{j \in \{1, \dots, n\} : h s_j \equiv \pm 1 \pmod q\}$ (so $|J(h)| = M$). Each $j \in J(h)$ contributes one vanishing factor $(z - \xi_q)$ and one non-vanishing factor evaluating at $z = \xi_q$ to $\xi_q - \xi_q^{-1}$. Each $i \notin J(h)$ has $r_i := h s_i \in (\Z/q\Z)^\times \setminus \{\pm 1\}$ and satisfies
\begin{equation}\label{eq:cos-diff}
(\xi_q - \xi_q^{r_i})(\xi_q - \xi_q^{-r_i})
= \xi_q\bigl(\xi_q + \xi_q^{-1} - \xi_q^{r_i} - \xi_q^{-r_i}\bigr)
= 2\xi_q\!\left(\cos\frac{2\pi}{q} - \cos\frac{2\pi r_i}{q}\right).
\end{equation}
The unique representative of $r_i$ in $\{0, \dots, q - 1\}$ lies in $\{2, 3, \dots, q - 2\}$. Since $\cos$ is strictly decreasing on $[0, \pi]$ and symmetric about $\pi$, we have $\cos\frac{2\pi}{q} - \cos\frac{2\pi r_i}{q} > 0$ strictly for every $i \notin J(h)$. Therefore
\begin{equation}\label{eq:leading-laurent}
\lim_{z \to \xi_q} (z - \xi_q)^M F_{L(q; s)}(z)
= \frac{1 - \xi_q^2}{q(\xi_q - \xi_q^{-1})^M (2\xi_q)^{n - M}} \sum_{h \in H_{\max}(s)} \prod_{i \notin J(h)} \frac{1}{\cos\frac{2\pi}{q} - \cos\frac{2\pi h s_i}{q}} \;\neq\; 0,
\end{equation}
as every term in the nonempty sum is strictly positive. Thus $\ord_{z = \xi_q} F_{L(q; s)}(z) = M(s)$.

(2) Assume $M(s) = 1$ and fix $m \in (\Z/q\Z)^\times$. As above, $T_{h, s}(z)$ has a pole at $z = \xi_q^m$ if and only if $h \equiv \pm m s_j^{-1} \pmod q$ for some $j \in \{1, \dots, n\}$. Since $M(s) = 1$ and $2m \not\equiv 0 \pmod q$ (as $q \ge 3$ and $\gcd(m, q) = 1$), these $2n$ values of $h \bmod q$ are pairwise distinct and each gives a simple pole. Moreover, $h = +m s_j^{-1}$ and $h = -m s_j^{-1}$ yield the same residue because $(z - \xi_q^{mr})(z - \xi_q^{-mr})$ is even in $r$. Using $\frac{1 - \xi_q^{2m}}{\xi_q^m - \xi_q^{-m}} = -\xi_q^m$, the factor $2$ from the sign pair $\pm m s_j^{-1}$, and $(\xi_q^m - \xi_q^{mr})(\xi_q^m - \xi_q^{-mr}) = 2\xi_q^m\bigl(\cos\frac{2\pi m}{q} - \cos\frac{2\pi m r}{q}\bigr)$ produces
\[
\Res_{z = \xi_q^m} F_{L(q; s)}(z)
= \frac{1 - \xi_q^{2m}}{q} \cdot \frac{2}{\xi_q^m - \xi_q^{-m}} \cdot \frac{1}{(2\xi_q^m)^{n - 1}}\,\Phi_s(m)
= -\frac{1}{q \cdot 2^{n - 2}\xi_q^{(n - 2)m}}\,\Phi_s(m). \qedhere
\]
\end{proof}

Applying the identity $|\cos(2\pi x) - \cos(2\pi y)| = 2|\sin(\pi(y - x))|\,|\sin(\pi(y + x))|$ together with the $1$-periodicity of $|\sin(\pi x)|$, for any off-diagonal $t \in \Omega(n, q)$, any $m \in (\Z/q\Z)^\times$, and any integer $k$ with $\gcd(k, q) = 1$, each summand of $\Phi_t(k m)$ satisfies the exact modulus formula
\begin{equation}\label{eq:modulus-identity}
\bigl|T_{t, b}(k m)\bigr| = \frac{1}{2^{n - 1}} \prod_{\substack{a \neq b \\ \varepsilon \in \{+1, -1\}}} \frac{1}{\bigl|\sin(\pi k \beta_{a, b, \varepsilon})\bigr|},
\qquad
\beta_{a, b, \varepsilon} := \frac{\tilde{r}_{a, b, \varepsilon}}{q} \in \bigl(-\tfrac{1}{2}, \tfrac{1}{2}\bigr] \setminus \{0\},
\end{equation}
where $\tilde{r}_{a, b, \varepsilon} \in (-q/2, q/2] \setminus \{0\}$ is the unique centered representative of $m(t_a t_b^{-1} - \varepsilon) \pmod q$. Throughout the paper we write $e(x) := e^{2\pi i x}$ and $\|x\|_{\T} := \dist(x, \Z) \in [0, 1/2]$, and use the elementary bounds $2\|x\|_{\T} \le |\sin(\pi x)| \le \pi\|x\|_{\T}$ valid for all $x \in \R$.

\section{Sharp All-Dimension Classification for \texorpdfstring{$\phi(q) \le 8$}{phi(q) <= 8}}\label{sec:small-totient}

In this section we prove Theorem~\ref{thm:small-totient}. Direct enumeration of Euler's totient function $\phi(q) = \prod_{p^e \parallel q} p^{e - 1}(p - 1)$ shows that there are exactly $18$ positive integers with $\phi(q) \le 8$:
\begin{align*}
\phi(q) = 1 &: \{1, 2\}, &
\phi(q) = 2 &: \{3, 4, 6\}, &
\phi(q) = 4 &: \{5, 8, 10, 12\}, \\
\phi(q) = 6 &: \{7, 9, 14, 18\}, &
\phi(q) = 8 &: \{15, 16, 20, 24, 30\}.
\end{align*}
For $q \in \{1, 2\}$, we have $\#\lens(n, q) = 1$ for every $n \ge 1$, so spectral uniqueness holds trivially. Fix now $q \ge 3$ with $\phi(q) \le 8$, set $q_0 := \phi(q)/2 \in \{1, 2, 3, 4\}$, and let $G_q := (\Z/q\Z)^\times / \{\pm 1\}$ ($|G_q| = q_0$). Choose representatives $1 = r_0 < r_1 < \dots < r_{q_0 - 1} < q/2$ of $G_q$. Each isometry class $[s] \in \lens(n, q)$ is uniquely determined by the $G_q$-orbit of its multiplicity tuple $(m_s(r_0), \dots, m_s(r_{q_0 - 1})) \in \Z_{\ge 0}^{q_0}$ with $\sum_k m_s(r_k) = n$. By Lemma~\ref{lem:residues}(1) and \eqref{eq:leading-laurent}, the spectrum $\Spec(L(q; s))$ always determines $M(s) = \max_k m_s(r_k)$ together with the normalized strictly positive leading Laurent coefficient
\begin{equation}\label{eq:Cs}
C(s) := \frac{1}{2} \sum_{h \in H_{\max}(s)} \prod_{i \notin J(h)} \frac{1}{\cos\frac{2\pi}{q} - \cos\frac{2\pi h s_i}{q}} \;\in\; \Q(\xi_q)^+.
\end{equation}

\subsection{The cases \texorpdfstring{$\phi(q) \le 6$}{phi(q) <= 6} (short unified proof)}

All-dimension spectral uniqueness for $\phi(q) \le 6$ was first proved by \'Alzaga and Lauret~\cite[Proposition~3.1]{AL26}. For completeness and as a warm-up for $\phi(q) = 8$, the leading Laurent invariant $(M(s), C(s))$ yields an immediate unified proof:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
\item \textbf{$q_0 = 1$ ($q \in \{3, 4, 6\}$):} $\#\lens(n, q) = 1$ trivially.
\item \textbf{$q_0 = 2$ ($q \in \{5, 8, 10, 12\}$):} Here $G_q \cong C_2$ exchanges the two coordinates, so $M(s) = \max(m_s(r_0), m_s(r_1))$ and $m_s(r_0) + m_s(r_1) = n$ uniquely determine the $G_q$-orbit.
\item \textbf{$q_0 = 3$ ($q \in \{7, 9, 14, 18\}$):} Here $G_q = \langle r \rangle \cong C_3$ acts transitively on $\{1, r, r^2\}$, with ordered representatives $(1, 2, 3)$ for $q = 7$ ($r = 2$), $(1, 2, 4)$ for $q = 9$ ($r = 2$), $(1, 3, 5)$ for $q = 14$ ($r = 3$), and $(1, 5, 7)$ for $q = 18$ ($r = 5$). Setting $\alpha := \cos\frac{2\pi}{q} - \cos\frac{2\pi r}{q}$ and $\beta := \cos\frac{2\pi}{q} - \cos\frac{2\pi r^2}{q}$, strict monotonicity of $\cos$ on $[0, \pi]$ yields $0 < \alpha < \beta$ in all four cases. Normalize the $C_3$-orbit to $(m_s(1), m_s(r), m_s(r^2)) = (a, b, c)$ with $a = M(s) \ge \max(b, c)$ and $a + b + c = n$:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item If $a > \max(b, c)$: $H_{\max}(s) = \{\pm 1\}$ and $C(a, b, c) = \alpha^{-b}\beta^{-c} = \beta^{-(n - a)}(\beta/\alpha)^b$, which is strictly increasing in $b$.
\item If $a = b > c$ ($2a + c = n$, a unique $C_3$-orbit): $H_{\max}(s) = \{\pm 1, \pm r^{-1}\}$ and
\[
C(a, a, c) = \alpha^{-a}\beta^{-c} + \alpha^{-c}\beta^{-a} > \alpha^{-a}\beta^{-c} = \beta^{-(n - a)}(\beta/\alpha)^a > \beta^{-(n - a)}(\beta/\alpha)^{b'} = C(a, b', c')
\]
for every strict-maximum tuple $(a, b', c')$ with $b' \le a - 1$.
\item If $a = b = c$ ($3a = n$): this is the unique class with $M(s) = a$.
\end{enumerate}
Hence $(M(s), C(s))$ is injective on $\lens(n, q)$.
\end{itemize}

\subsection{The new cases \texorpdfstring{$q \in \{15, 30\}$}{q in {15, 30}} (\texorpdfstring{$G_q \cong C_4$}{Gq = C4})}

Here $G_q = \langle r \rangle \cong C_4$ has cyclic ordered representatives $(1, r_1, r_2, r_3)$ with $1 < r_1 < r_2 < r_3 < q/2$: specifically $(1, 2, 4, 7)$ for $q = 15$ ($r = 2$, $2^2 = 4$, $2^3 \equiv -7$) and $(1, 7, 11, 13)$ for $q = 30$ ($r = 7$, $7^2 \equiv -11$, $7^3 \equiv 13$). Normalize the $C_4$-orbit to $(a, b, c, d) := (m_s(1), m_s(r_1), m_s(r_2), m_s(r_3))$ with $a = M(s) = \max(a, b, c, d)$, and put $D_k := \cos\frac{2\pi}{q} - \cos\frac{2\pi r_k}{q}$ ($k = 1, 2, 3$), so that $0 < D_1 < D_2 < D_3$. We extract three auxiliary spectral invariants:

\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{Pole order at $z = \xi_5 = \xi_q^{q/5}$.} A summand $T_{h, s}(z)$ can have a pole at $z = \xi_5$ only when $h \in \{\pm q/5, \pm 2q/5\}$. Because $1, r_2 \equiv \pm 1 \pmod 5$ and $r_1, r_3 \equiv \pm 2 \pmod 5$ for both $q = 15$ and $q = 30$, the summands $h = \pm q/5$ have pole order $a + c$ at $z = \xi_5$ and $h = \pm 2q/5$ have pole order $b + d$ (where order $0$ simply means the summand is holomorphic at $z = \xi_5$). Since $a + b + c + d = n \ge 1$, we have $\max(a + c, b + d) \ge 1$, and all non-vanishing factors equal $2\xi_5(\cos\frac{2\pi}{5} - \cos\frac{4\pi}{5})$ with $\cos\frac{2\pi}{5} - \cos\frac{4\pi}{5} > 0$, preventing cancellation even when $a + c = b + d$. Thus $\ord_{z = \xi_5} F_{L(q; s)}(z) = \max(a + c, b + d)$, which determines the unordered pair $\{a + c, b + d\}$.

\item \textbf{Exact $3$-adic valuations ($v_3(3) = 1$).} Since $3$ is inert in $\Q(\xi_5)$ (as $3$ generates $(\Z/5\Z)^\times$) and totally ramified in $\Q(\xi_3)$, there is a unique prime ideal above $3$ in $\Q(\xi_{15}) = \Q(\xi_{30})$ and hence in its maximal real subfield $\Q(\xi_q)^+$; thus the normalized $3$-adic valuation $v_3$ on $\Q(\xi_q)^+$ (with $v_3(3) = 1$) is canonical and extends uniquely to $\Q(\xi_q)$ (squaring $2 D_k$, or extending $v_3$ to $\overline{\Q}$, handles the individual sine factors below). Writing $2 D_k = \bigl(2\sin\frac{\pi(r_k - 1)}{q}\bigr)\bigl(2\sin\frac{\pi(r_k + 1)}{q}\bigr)$ yields:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item for $q = 15$: $2 D_1 = (2\sin\frac{\pi}{15})(2\sin\frac{\pi}{5})$, $2 D_2 = \sqrt{3}\,(2\sin\frac{\pi}{5})$, $2 D_3 = (2\sin\frac{2\pi}{5})(2\sin\frac{7\pi}{15})$;
\item for $q = 30$: $2 D_1 = (2\sin\frac{\pi}{5})(2\sin\frac{4\pi}{15})$, $2 D_2 = \sqrt{3}\,(2\sin\frac{2\pi}{5})$, $2 D_3 = (2\sin\frac{2\pi}{5})(2\sin\frac{7\pi}{15})$.
\end{itemize}
Since $2\sin\frac{u\pi}{15}$ ($\gcd(u, 15) = 1$) is a cyclotomic unit ($|N_{\Q(\xi_{15})/\Q}(1 - \xi_{15}^u)| = \Phi_{15}(1) = 1$) and $2\sin\frac{u\pi}{5}$ ($5 \nmid u$) divides $5$ only ($\Phi_5(1) = 5$), we obtain
\begin{equation}\label{eq:v3-q15}
v_3(D_1) = 0, \qquad v_3(D_2) = \frac{1}{2}, \qquad v_3(D_3) = 0.
\end{equation}

\item \textbf{Reversed-order Galois conjugate.} Let $\sigma = \sigma_{r_3} \in \Gal(\Q(\xi_q)^+/\Q)$ be the restriction of the automorphism $\xi_q \mapsto \xi_q^{r_3}$ of $\Q(\xi_q)$. Since $r_3 r_1 \equiv \pm 1$, $r_3 r_2 \equiv \pm r_1$, and $r_3^2 \equiv \pm r_2 \pmod q$, direct evaluation gives $\sigma(D_k) = -E_k < 0$, where $E_1 := \cos\frac{2\pi}{q} - \cos\frac{2\pi r_3}{q}$, $E_2 := \cos\frac{2\pi r_1}{q} - \cos\frac{2\pi r_3}{q}$, and $E_3 := \cos\frac{2\pi r_2}{q} - \cos\frac{2\pi r_3}{q}$ satisfy the \emph{reversed} order $0 < E_3 < E_2 < E_1$. Thus $(-1)^{n - a}\sigma(C(s)) > 0$ is obtained from $C(s)$ by replacing $D_k \mapsto E_k$ in every summand.
\end{enumerate}

We partition the five $C_4$-multiplicity types according to whether $\max(a + c, b + d)$ equals $2a$ or is strictly less than $2a$.

\medskip
\noindent\textbf{Regime I: $\max(a + c, b + d) = 2a$.} Only Type~4 $(a, a, a, a)$ (iff $n = 4a$, unique), Type~3 $(a, a, a, d)$ ($d < a$, unique $C_4$-orbit for given $(n, a)$), and Type~2-opp $(a, b, a, d)$ ($b, d < a$, with $b \ge d$ by a $C_4$-shift of order $2$) occur.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Within Type~2-opp:}
\[
D_2^a C_{\mathrm{T2o}}(a, b, a, d)
= D_1^{-b} D_3^{-d} + D_1^{-d} D_3^{-b}
= 2(D_1 D_3)^{-(n - 2a)/2} \cosh\!\left(\frac{b - d}{2}\log\frac{D_3}{D_1}\right)
\]
is strictly increasing in $b - d \ge 0$, uniquely recovering $\{b, d\}$.
\item \emph{Type~3 vs.\ Type~2-opp:} If Type~3 $(a, a, a, d)$ and Type~2-opp $(a, b', a, d')$ share $(n, a)$, then $3a + d = n$, $b' + d' = a + d$, and $d < d' \le b' < a$, so $|b' - d'| \le a - d - 2 < a - d$. Hence
\begin{align*}
D_2^a C_{\mathrm{T3}}(a, a, a, d)
&= \bigl(D_1^{-a} D_3^{-d} + D_1^{-d} D_3^{-a}\bigr) + D_2^{a - d} D_1^{-a} D_3^{-a} \\
&> D_1^{-a} D_3^{-d} + D_1^{-d} D_3^{-a}
> D_2^a C_{\mathrm{T2o}}(a, b', a, d').
\end{align*}
\end{itemize}

\noindent\textbf{Regime II: $\max(a + c, b + d) < 2a$.} Only Type~1 ($a > b, c, d$) and Type~2-adj ($a = b > c, d$, with $H_{\max}(s) = \{\pm 1, \pm r_3\}$) occur.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Within Type~1:} $C_{\mathrm{T1}}(a, b, c, d) = D_1^{-b} D_2^{-c} D_3^{-d}$. By \eqref{eq:v3-q15}, $v_3(C_{\mathrm{T1}}) = -c/2$ determines $c$; then $b + d = n - a - c$ is fixed and $D_2^c C_{\mathrm{T1}} = D_3^{-(n - a - c)}(D_3/D_1)^b$ determines $b$ and $d$.
\item \emph{Within Type~2-adj:} The pair $\{a + c, a + d\}$ determines $\{c, d\}$, leaving at most $(a, a, c, d)$ versus $(a, a, d, c)$ with $c > d$. Since $0 < D_1 < D_2 < D_3$ and $c > d$, both summands strictly separate:
\begin{align*}
C_{\mathrm{T2a}}(a, a, c, d)
&= D_1^{-a} D_2^{-c} D_3^{-d} + D_1^{-c} D_2^{-d} D_3^{-a} \\
&> D_1^{-a} D_2^{-d} D_3^{-c} + D_1^{-d} D_2^{-c} D_3^{-a}
= C_{\mathrm{T2a}}(a, a, d, c).
\end{align*}
\item \emph{Type~2-adj vs.\ Type~1:} Suppose Type~2-adj $(a, a, c, d)$ and Type~1 $(a, b', c', d')$ ($b', c', d' < a$) share all invariants, so $\{a + c', b' + d'\} = \{a + c, a + d\}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item If $c = d$: then $c' = c$ and $b' + d' = a + c$ with $b' < a$, giving
\[
C_{\mathrm{T2a}} > D_1^{-a} D_2^{-c} D_3^{-c} = D_2^{-c} D_3^{-(a + c)}(D_3/D_1)^a > D_2^{-c} D_3^{-(a + c)}(D_3/D_1)^{b'} = C_{\mathrm{T1}}.
\]
\item If $c > d$: by \eqref{eq:v3-q15} and the ultrametric triangle inequality, $v_3(C_{\mathrm{T2a}}) = -c/2 = v_3(C_{\mathrm{T1}})$, forcing $c' = c$ and $b' + d' = a + d$ ($b' < a$), whence $C_{\mathrm{T2a}} > D_1^{-a} D_2^{-c} D_3^{-d} > D_1^{-b'} D_2^{-c} D_3^{-d'} = C_{\mathrm{T1}}$.
\item If $c < d$: by \eqref{eq:v3-q15}, $v_3(C_{\mathrm{T2a}}) = -d/2 = v_3(C_{\mathrm{T1}})$, forcing $c' = d$ and $b' + d' = a + c$ ($d' < a$). Applying $(-1)^{n - a}\sigma$ and using $E_1/E_3 > 1$ yields
\begin{align*}
(-1)^{n - a}\sigma(C_{\mathrm{T2a}})
&= E_1^{-a} E_2^{-c} E_3^{-d} + E_1^{-c} E_2^{-d} E_3^{-a}
> E_1^{-c} E_2^{-d} E_3^{-a} \\
&= E_2^{-d} E_1^{-(a + c)}(E_1/E_3)^a
> E_2^{-d} E_1^{-(a + c)}(E_1/E_3)^{d'}
= (-1)^{n - a}\sigma(C_{\mathrm{T1}}).
\end{align*}
\end{enumerate}
\end{itemize}
Therefore $\unique(n, q) = \lens(n, q)$ for $q \in \{15, 30\}$ and every $n \ge 1$.

\subsection{The new case \texorpdfstring{$q = 24$}{q = 24} (\texorpdfstring{$G_{24} \cong C_2 \times C_2$}{G24 = C2 x C2})}

Here $G_{24} = \{1, 5, 7, 11\} \cong C_2 \times C_2$ acts regularly on $\{1, 5, 7, 11\}$. Normalize the $G_{24}$-orbit to $(a, b, c, d) := (m_s(1), m_s(5), m_s(7), m_s(11))$ with $a = M(s) = \max(a, b, c, d)$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item At $z = \xi_8 = \xi_{24}^3$ (poles can occur only for $h \in \{\pm 3, \pm 9\}$, with $1, 7 \equiv \pm 1 \pmod 8$, $5, 11 \equiv \pm 3 \pmod 8$, and positive factor $\cos\frac{\pi}{4} - \cos\frac{3\pi}{4} = \sqrt{2}$), we have $\ord_{z = \xi_8} F_{L(24; s)}(z) = \max(a + c, b + d)$.
\item At $z = \xi_{12} = \xi_{24}^2$ (poles can occur only for $h \in \{\pm 2, \pm 10\}$, with $1, 11 \equiv \pm 1 \pmod{12}$, $5, 7 \equiv \pm 5 \pmod{12}$, and positive factor $\cos\frac{\pi}{6} - \cos\frac{5\pi}{6} = \sqrt{3}$), we have $\ord_{z = \xi_{12}} F_{L(24; s)}(z) = \max(a + d, b + c)$.
\item At $z = \xi_{24}$, using $\cos\frac{\pi}{12} = \frac{\sqrt{6} + \sqrt{2}}{4}$ and $\cos\frac{5\pi}{12} = \frac{\sqrt{6} - \sqrt{2}}{4}$, the denominators evaluate in closed form to
\[
D_5 = \frac{1}{\sqrt{2}}, \qquad D_7 = \frac{\sqrt{3}}{\sqrt{2}}, \qquad D_{11} = \frac{1 + \sqrt{3}}{\sqrt{2}}.
\]
Set $C^*(s) := 2^{-(n - a)/2} C(s) \in \Q(\sqrt{3})$, which replaces each product $D_5^{-x} D_7^{-y} D_{11}^{-z}$ ($x + y + z = n - a$) by $3^{-y/2}(1 + \sqrt{3})^{-z}$. Both $2$ and $3$ are totally ramified in $\Q(\sqrt{3})$, so the normalized $2$-adic and $3$-adic valuations on $\Q(\sqrt{3})$ are canonical. Because $(1 + \sqrt{3})^2 = 2(2 + \sqrt{3})$ and $2 + \sqrt{3}$ is a unit in $\Z[\sqrt{3}]$ ($2^2 - 3 = 1$), they satisfy
\begin{equation}\label{eq:v2v3-q24}
v_3(\sqrt{3}) = \frac{1}{2}, \quad v_3(1 + \sqrt{3}) = 0;
\qquad
v_2(\sqrt{3}) = 0, \quad v_2(1 + \sqrt{3}) = \frac{1}{2}.
\end{equation}
\end{enumerate}

Classify by the pair $(\ord_{\xi_8}, \ord_{\xi_{12}})$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $\ord_{\xi_8} = \ord_{\xi_{12}} = 2a$: Type~4 $(a, a, a, a)$ (iff $n = 4a$) or Type~3 $(a, a, a, n - 3a)$ (unique $G_{24}$-orbit).
\item $\ord_{\xi_8} = 2a > \ord_{\xi_{12}}$: exclusively Type~2-7 $(a, b, a, d)$ ($b, d < a$; normalize $b \ge d$ via $h = 7$); then $\ord_{\xi_{12}} = a + b$ determines $b$ and $d$.
\item $\ord_{\xi_{12}} = 2a > \ord_{\xi_8}$: exclusively Type~2-11 $(a, b, c, a)$ ($b, c < a$; normalize $b \ge c$ via $h = 11$); then $\ord_{\xi_8} = a + b$ determines $b$ and $c$.
\item $\ord_{\xi_8} < 2a$ and $\ord_{\xi_{12}} < 2a$: only Type~1 $(a, b, c, d)$ ($b, c, d < a$) and Type~2-5 $(a, a, c, d)$ ($c, d < a$; normalize $c \ge d$ via $h = 5$) occur:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item \emph{Within Type~1:} $C_1^* = 3^{-c/2}(1 + \sqrt{3})^{-d}$; by \eqref{eq:v2v3-q24}, $(v_3, v_2) = (-c/2, -d/2)$ uniquely determines $(a, b, c, d)$.
\item \emph{Within Type~2-5:} $\ord_{\xi_8} = a + c$ determines $c$ and $d = n - 2a - c$.
\item \emph{Type~2-5 vs.\ Type~1:} For Type~2-5 $(a, a, c, d)$ ($c \ge d$) and Type~1 $(a, b', c', d')$ ($b', c', d' < a$), we have $C_{2\text{-}5}^* = 3^{-c/2}(1 + \sqrt{3})^{-d} + 3^{-d/2}(1 + \sqrt{3})^{-c}$. If $c > d$, then \eqref{eq:v2v3-q24} gives $v_3(C_{2\text{-}5}^*) = -c/2 \implies c' = c$ and $v_2(C_{2\text{-}5}^*) = -c/2 \implies d' = c$, yielding the contradiction $C_{2\text{-}5}^* > 3^{-c/2}(1 + \sqrt{3})^{-d} > 3^{-c/2}(1 + \sqrt{3})^{-c} = C_1^*$. If $c = d$, then $C_{2\text{-}5}^* = 2 \cdot 3^{-c/2}(1 + \sqrt{3})^{-c}$ gives $v_3 = -c/2 \implies c' = c$ and $v_2 = 1 - c/2 \implies d' = c - 2$, forcing $b' = (2a + 2c) - a - c - (c - 2) = a + 2 > a$, contradiction.
\end{enumerate}
\end{itemize}
Thus $\unique(n, 24) = \lens(n, 24)$ for every $n \ge 1$.

\subsection{Sharpness at \texorpdfstring{$q = 16$}{q = 16} and \texorpdfstring{$q = 20$}{q = 20} (\texorpdfstring{$n = 5$}{n = 5})}

The remaining two orders with $\phi(q) = 8$ are $q = 16$ and $q = 20$; the following $n = 5$ isospectral pairs were found computationally in \cite[Table~1]{LL24}, and we provide a three-line computer-free algebraic verification. Set $(a, c, b, d) := (1, 3, 5, 7)$ for $q = 16$ and $(a, c, b, d) := (1, 3, 7, 9)$ for $q = 20$, and define the $5$-tuples $s := (a, a, c, c, b)$ and $t := (a, a, c, c, d)$.

\medskip
\noindent\textbf{Non-isometry.} In $G_q = \{a, c, b, d\}$, $b$ is the unique singleton of $s$ and $d$ is the unique singleton of $t$. The unique element $u \in G_q$ sending $b \mapsto d$ is $u = 5$ for $q = 16$ (resp.\ $u = 7$ for $q = 20$), which maps the multiset $\{a, a, c, c, b\}$ to $\{b, b, a, a, d\} \neq \{a, a, c, c, d\}$. Thus $L(q; s) \not\cong L(q; t)$.

\medskip
\noindent\textbf{Exact isospectrality.} We verify $F_{L(q; s)}(z) \equiv F_{L(q; t)}(z)$ directly:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Non-coprime $h$ ($\gcd(h, q) > 1$):} For $q = 16$, terms with $h \in \{0, 4, 8, 12\}$ match identically ($5 \equiv 1$ and $7 \equiv -1 \pmod 4$), while $h = \pm 2$ and $h = \pm 6$ exchange under $h \mapsto 3h$ ($\{2, 2, 6, 6, 6\} \leftrightarrow \{2, 2, 2, 6, 6\}$). For $q = 20$, terms with $h \in \{0, \pm 5, 10\}$ match identically ($7 \equiv -1$ and $9 \equiv 1 \pmod 4$), while $h = \pm 2 \leftrightarrow \pm 6$ and $h = \pm 4 \leftrightarrow \pm 8$ exchange under $h \mapsto 3h$.
\item \emph{Coprime $h$ ($h \in \{\pm a, \pm c, \pm b, \pm d\}$):} Put $p_r(z) := (z - \xi_q^r)(z - \xi_q^{-r}) = z^2 - 2\cos(\frac{2\pi r}{q}) z + 1$ and $P := p_a p_c p_b p_d$. In both $q = 16$ and $q = 20$, as $h$ ranges over $\{a, c, b, d\}$, the four unsigned multisets $h \cdot s \bmod q$ are $\{a^2, c^2, b\}, \{c^2, d^2, a\}, \{b^2, a^2, d\}, \{d^2, b^2, c\}$, whereas $h \cdot t \bmod q$ are $\{a^2, c^2, d\}, \{c^2, d^2, b\}, \{b^2, a^2, c\}, \{d^2, b^2, a\}$. Clearing denominators over $P^2$ yields the exact polynomial factorization
\begin{align*}
\sum_{h \in \{a, c, b, d\}} \bigl(T_{h, s}(z) - T_{h, t}(z)\bigr)
&= \frac{(p_b p_d^2 + p_a p_b^2 + p_c^2 p_d + p_a^2 p_c) - (p_b^2 p_d + p_a^2 p_b + p_c p_d^2 + p_a p_c^2)}{P^2} \\
&= \frac{(p_b - p_c)(p_d - p_a)\bigl[(p_d + p_a) - (p_b + p_c)\bigr]}{P^2} \;\equiv\; 0,
\end{align*}
because $a + d = b + c = q/2$ gives $\cos\frac{2\pi d}{q} = -\cos\frac{2\pi a}{q}$ and $\cos\frac{2\pi b}{q} = -\cos\frac{2\pi c}{q}$ (Figure~\ref{fig:unit-circle-sharp}), and hence $p_a(z) + p_d(z) = 2(z^2 + 1) = p_b(z) + p_c(z)$ identically. Since $T_{-h, \cdot} = T_{h, \cdot}$, we conclude $F_{L(q; s)}(z) \equiv F_{L(q; t)}(z)$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:small-totient}. \hfill$\square$

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\sffamily]

\begin{scope}[shift={(0,0)}]
  \node[font=\sffamily\bfseries\small, anchor=south] at (0, 2.95)
    {$q = 16$ ($G_{16} \cong C_4$): Mirror-Symmetric Cosines};
  \node[font=\sffamily\scriptsize, text=failred, anchor=south] at (0, 2.52)
    {$n = 5$ twins: $L(16;1,1,3,3,5) \cong_{\mathrm{spec}} L(16;1,1,3,3,7)$};

  \def\R{1.85}
  \draw[black!35, line width=0.6pt, -{Stealth[length=4pt]}] (-2.30, 0) -- (2.40, 0) node[right, font=\sffamily\scriptsize] {$\operatorname{Re} z$};
  \draw[black!35, line width=0.6pt, -{Stealth[length=4pt]}] (0, -0.25) -- (0, 2.15) node[above, font=\sffamily\scriptsize] {$\operatorname{Im} z$};
  \draw[black!75, line width=0.9pt] (\R, 0) arc[start angle=0, end angle=180, radius=\R];

  \coordinate (P1) at ({\R*cos(22.5)},  {\R*sin(22.5)});
  \coordinate (P3) at ({\R*cos(67.5)},  {\R*sin(67.5)});
  \coordinate (P5) at ({\R*cos(112.5)}, {\R*sin(112.5)});
  \coordinate (P7) at ({\R*cos(157.5)}, {\R*sin(157.5)});

  \draw[failred, line width=1.0pt, dashed] (P1) -- (P7);
  \draw[accentblue, line width=1.0pt, densely dotted] (P3) -- (P5);

  \draw[failred!65, line width=0.7pt, dashed] (P1) -- ({\R*cos(22.5)}, 0);
  \draw[failred!65, line width=0.7pt, dashed] (P7) -- ({\R*cos(157.5)}, 0);
  \draw[accentblue!65, line width=0.7pt, densely dotted] (P3) -- ({\R*cos(67.5)}, 0);
  \draw[accentblue!65, line width=0.7pt, densely dotted] (P5) -- ({\R*cos(112.5)}, 0);

  \fill[failred] (P1) circle (2.8pt) node[right=2pt, font=\sffamily\scriptsize\bfseries, text=failred] {$\xi_{16}^1$ ($a$)};
  \fill[failred] (P7) circle (2.8pt) node[left=2pt, font=\sffamily\scriptsize\bfseries, text=failred] {$\xi_{16}^7$ ($d$)};
  \fill[accentblue] (P3) circle (2.8pt) node[above right=1pt, font=\sffamily\scriptsize\bfseries, text=accentblue] {$\xi_{16}^3$ ($c$)};
  \fill[accentblue] (P5) circle (2.8pt) node[above left=1pt, font=\sffamily\scriptsize\bfseries, text=accentblue] {$\xi_{16}^5$ ($b$)};

  \node[font=\sffamily\scriptsize, text=failred, below=2pt] at ({\R*cos(22.5)+0.15}, 0) {$+\!\cos\frac{\pi}{8}$};
  \node[font=\sffamily\scriptsize, text=failred, below=2pt] at ({\R*cos(157.5)-0.15}, 0) {$-\!\cos\frac{\pi}{8}$};
  \node[font=\sffamily\scriptsize, text=accentblue, below=2pt] at ({\R*cos(67.5)+0.05}, -0.34) {$+\!\cos\frac{3\pi}{8}$};
  \node[font=\sffamily\scriptsize, text=accentblue, below=2pt] at ({\R*cos(112.5)-0.05}, -0.34) {$-\!\cos\frac{3\pi}{8}$};

  \node[draw=failred!75, fill=failredfill!35, rounded corners=2.5pt, inner sep=4.5pt, font=\sffamily\scriptsize, align=center] at (0, -1.82)
    {$a + d = b + c = q/2 \implies p_a + p_d = 2(z^2 + 1) = p_b + p_c$\\
     (identical mirror geometry holds for $q = 20$: $\{1, 3, 7, 9\}$)};
\end{scope}

\begin{scope}[shift={(8.2,0)}]
  \node[font=\sffamily\bfseries\small, anchor=south] at (0, 2.95)
    {$q = 15$ ($G_{15} \cong C_4$): Asymmetric Cosines};
  \node[font=\sffamily\scriptsize, text=newgreen, anchor=south] at (0, 2.52)
    {Rigid in every odd dimension ($D_1 < D_2 < D_3$, $v_3(D_2) = \frac{1}{2}$)};

  \def\R{1.85}
  \draw[black!35, line width=0.6pt, -{Stealth[length=4pt]}] (-2.30, 0) -- (2.40, 0) node[right, font=\sffamily\scriptsize] {$\operatorname{Re} z$};
  \draw[black!35, line width=0.6pt, -{Stealth[length=4pt]}] (0, -0.25) -- (0, 2.15) node[above, font=\sffamily\scriptsize] {$\operatorname{Im} z$};
  \draw[black!75, line width=0.9pt] (\R, 0) arc[start angle=0, end angle=180, radius=\R];

  \coordinate (Q1) at ({\R*cos(24)},  {\R*sin(24)});
  \coordinate (Q2) at ({\R*cos(48)},  {\R*sin(48)});
  \coordinate (Q4) at ({\R*cos(96)},  {\R*sin(96)});
  \coordinate (Q7) at ({\R*cos(168)}, {\R*sin(168)});

  \draw[newgreen!70, line width=0.75pt, dashed] (Q1) -- ({\R*cos(24)}, 0);
  \draw[newgreen!70, line width=0.75pt, dashed] (Q2) -- ({\R*cos(48)}, 0);
  \draw[newgreen!70, line width=0.75pt, dashed] (Q4) -- ({\R*cos(96)}, 0);
  \draw[newgreen!70, line width=0.75pt, dashed] (Q7) -- ({\R*cos(168)}, 0);

  \draw[newgreen, line width=1.1pt, |-|] ({\R*cos(48)}, -0.28) -- ({\R*cos(24)}, -0.28);
  \node[font=\sffamily\scriptsize\bfseries, text=newgreen, anchor=west] at ({\R*cos(24) + 0.08}, -0.28) {$D_1$};

  \draw[newgreen, line width=1.1pt, |-|] ({\R*cos(96)}, -0.66) -- ({\R*cos(24)}, -0.66);
  \node[font=\sffamily\scriptsize\bfseries, text=newgreen, anchor=west] at ({\R*cos(24) + 0.08}, -0.66) {$D_2$};

  \draw[newgreen, line width=1.1pt, |-|] ({\R*cos(168)}, -1.04) -- ({\R*cos(24)}, -1.04);
  \node[font=\sffamily\scriptsize\bfseries, text=newgreen, anchor=west] at ({\R*cos(24) + 0.08}, -1.04) {$D_3$};

  \fill[newgreen] (Q1) circle (2.8pt) node[right=2pt, font=\sffamily\scriptsize\bfseries, text=newgreen] {$\xi_{15}^1$};
  \fill[newgreen] (Q2) circle (2.8pt) node[above right=1pt, font=\sffamily\scriptsize\bfseries, text=newgreen] {$\xi_{15}^2$};
  \fill[newgreen] (Q4) circle (2.8pt) node[above left=1pt, font=\sffamily\scriptsize\bfseries, text=newgreen] {$\xi_{15}^4$};
  \fill[newgreen] (Q7) circle (2.8pt) node[left=2pt, font=\sffamily\scriptsize\bfseries, text=newgreen] {$\xi_{15}^7$};

  \node[draw=newgreen!75, fill=priorgreenfill!55, rounded corners=2.5pt, inner sep=4.5pt, font=\sffamily\scriptsize, align=center] at (0, -1.82)
    {No mirror cosine pairing ($1+7 \neq 15/2$);\\
     pole at $\xi_5$, $v_3(D_2) = \frac{1}{2}$, and $\sigma_7$ separate all orbits};
\end{scope}

\end{tikzpicture}
\caption{\textbf{Unit-circle geometry behind the $\phi(q) = 8$ dichotomy (Theorem~\ref{thm:small-totient}).} \textbf{Left:} For $q = 16$ (and identically for $q = 20$), the four unsigned unit classes in $G_q \cong C_4$ form two supplementary pairs ($a + d = b + c = q/2$), so their real parts cancel in pairs ($\cos\frac{2\pi d}{q} = -\cos\frac{2\pi a}{q}$ and $\cos\frac{2\pi b}{q} = -\cos\frac{2\pi c}{q}$). This yields $p_a + p_d = 2(z^2 + 1) = p_b + p_c$ and drives the three-line cubic cancellation proving exact isospectrality at $n = 5$. \textbf{Right:} For $q = 15$ (also $G_{15} \cong C_4$), the four angles are asymmetric about $\pi/2$; the strictly ordered cosine gaps $0 < D_1 < D_2 < D_3$, exact valuation $v_3(D_2) = \frac{1}{2}$, pole order at $\xi_5$, and Galois conjugate $\sigma_7$ separate every multiplicity orbit in every odd dimension.}
\label{fig:unit-circle-sharp}
\end{figure}

\FloatBarrier

\section{The Pigeonhole Prime Band-Ladder and Elimination of Coordinate Inversion}\label{sec:band-ladder}

We now develop the two elementary analytic ingredients underlying Theorem~\ref{thm:main-density}, valid for arbitrary dimension parameter $n \ge 3$ and arbitrary (prime or composite) quotient order $q$.

\begin{lemma}[Sign-equivariant CRT spike-multiplier lift]\label{lem:crt-lift}
Let $q \ge 3$ and let $s \in \Omega(n, q)$ be off-diagonal. For any ordered triple $(i, j, \sigma) \in R := \{(i, j, \sigma) : 1 \le i \neq j \le n,\; \sigma \in \{+1, -1\}\}$, write $d_{ij}^\sigma := \gcd(s_i - \sigma s_j, q) = \gcd(s_i s_j^{-1} - \sigma, q)$. There exists an explicit unit $m_{ij}^\sigma = m(s_i s_j^{-1}, \sigma) \in (\Z/q\Z)^\times$ (depending only on $r := s_i s_j^{-1} \bmod q$ and $\sigma$) satisfying
\begin{equation}\label{eq:crt-lift}
m(r, \sigma)\,(r - \sigma) \;\equiv\; d(r, \sigma) \pmod q
\qquad\text{and}\qquad
m(-r, -\sigma) \;\equiv\; -m(r, \sigma) \pmod q,
\end{equation}
where $d(r, \sigma) := \gcd(r - \sigma, q)$.
\end{lemma}

\begin{proof}
First define $m(r, +1)$ for every $r \in (\Z/q\Z)^\times \setminus \{1\}$. Factor $q = \prod_p p^{e_p}$ and $d := \gcd(r - 1, q) = \prod_p p^{a_p}$ with $0 \le a_p \le e_p$. Since $r \not\equiv 1 \pmod q$, we have $1 \le d < q$ and $q' := q/d \ge 2$. Write $r - 1 \equiv d u \pmod q$ with $\gcd(u, q') = 1$, and define $m(r, +1) \pmod q$ via the Chinese Remainder Theorem at each prime power $p^{e_p} \parallel q$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $a_p < e_p$ (so $p \nmid u$), choose $m(r, +1) \pmod{p^{e_p}}$ to be the least positive lift of $u^{-1} \pmod{p^{e_p - a_p}}$. Then $p \nmid m(r, +1)$ and $m(r, +1)(d u) \equiv d \pmod{p^{e_p}}$.
\item If $a_p = e_p$ (so $p^{e_p} \mid d$), set $m(r, +1) \equiv 1 \pmod{p^{e_p}}$. Then $p \nmid m(r, +1)$ and $m(r, +1)(r - 1) \equiv 0 \equiv d \pmod{p^{e_p}}$.
\end{itemize}
Next, for every $r \in (\Z/q\Z)^\times \setminus \{-1\}$, set $m(r, -1) := -m(-r, +1) \pmod q$. Then $\gcd(m(r, -1), q) = 1$, $m(r, -1)(r + 1) = m(-r, +1)(-r - 1) \equiv \gcd(-r - 1, q) = d(r, -1) \pmod q$, and the sign-equivariance $m(-r, -\sigma) \equiv -m(r, \sigma) \pmod q$ holds identically for both $\sigma \in \{\pm 1\}$.
\end{proof}

\begin{lemma}[Fej\'er non-resonance bound]\label{lem:fejer}
For every integer $M \ge 2$, every real $L \ge 1$, and every $\beta \in \R$,
\begin{equation}\label{eq:fejer-general}
\#\bigl\{1 \le k \le L : \|k\beta\|_{\T} \le \tfrac{1}{2M}\bigr\}
\;\le\; \frac{\pi^2 L}{4M} + \frac{\pi^2}{2M} \sum_{h = 1}^{M - 1} \min\!\left(L,\, \frac{1}{2\|h\beta\|_{\T}}\right).
\end{equation}
In particular, if $\|h\beta\|_{\T} \ge M/L$ for all $h \in \{1, \dots, M - 1\}$, then
\begin{equation}\label{eq:fejer-clean}
\#\bigl\{1 \le k \le L : \|k\beta\|_{\T} \le \tfrac{1}{2M}\bigr\} \;<\; \frac{\pi^2 L}{2M}.
\end{equation}
\end{lemma}

\begin{proof}
Let $F_M(x) := \frac{1}{M}\bigl|\sum_{r = 0}^{M - 1} e(r x)\bigr|^2 = \frac{1}{M}\bigl(\frac{\sin(\pi M x)}{\sin(\pi x)}\bigr)^2 = \sum_{|h| < M}\bigl(1 - \frac{|h|}{M}\bigr)e(hx) \ge 0$ be the Fej\'er kernel. For $t := \|x\|_{\T} \in (0, \frac{1}{2M}]$, concavity of $\sin$ on $[0, \pi/2]$ gives $\sin(\pi M t) \ge 2 M t$ while $\sin(\pi t) \le \pi t$, whence $F_M(x) \ge \frac{4M}{\pi^2}$ (and $F_M(0) = M > \frac{4M}{\pi^2}$). Thus $\mathbf{1}_{\{\|x\|_{\T} \le \frac{1}{2M}\}} \le \frac{\pi^2}{4M} F_M(x)$. Summing over $1 \le k \le \lfloor L \rfloor$ and applying $\bigl|\sum_{k = 1}^{\lfloor L \rfloor} e(k y)\bigr| \le \min\bigl(L, \frac{1}{|\sin(\pi y)|}\bigr) \le \min\bigl(L, \frac{1}{2\|y\|_{\T}}\bigr)$ to each pair $\pm h$ ($1 \le h \le M - 1$) yields \eqref{eq:fejer-general}. Under the hypothesis $\|h\beta\|_{\T} \ge M/L$ for $1 \le h \le M - 1$, we have $\sum_{h = 1}^{M - 1} \frac{1}{2\|h\beta\|_{\T}} \le \frac{(M - 1)L}{2M} < \frac{L}{2}$, giving \eqref{eq:fejer-clean}.
\end{proof}

\subsection{Parameters and genericity conditions \textup{(G1)--(G3c)}}

Fix an integer $n \ge 3$ and real parameters $\alpha, \kappa > 0$ satisfying $\alpha + 2\kappa < \frac{1}{5}$. (To prove \eqref{eq:power-saving} for $\delta \in (0, 1/6)$ we will choose $\kappa := \delta/3$ and $\alpha := \frac{1}{6} - 2\kappa$.) For $q \ge 3$, define the ladder parameters
\begin{equation}\label{eq:params}
B := 2n(n - 1) + 1, \quad
D := q^\alpha, \quad
M := \bigl\lceil 200\pi^2 n^2 \log q \bigr\rceil, \quad
L_r := \left\lfloor \frac{q^{1 - \alpha - \kappa}}{(10 M)^r} \right\rfloor \;\; (0 \le r \le B - 1),
\end{equation}
together with $U := M q^{\alpha + 2\kappa}$ and $E := q^{\kappa/2}$. For an off-diagonal tuple $s \in \Omega(n, q)$ and any ordered triple $(i_0, j_0, \sigma_0) \in R$ ($|R| = 2n(n - 1)$), let $m_0 := m_{i_0 j_0}^{\sigma_0}$ from Lemma~\ref{lem:crt-lift} and define the set of $2n(n - 1) - 1$ non-spiking angles
\[
\Gamma_s(i_0, j_0, \sigma_0) := \left\{\frac{m_0(s_i s_j^{-1} - \sigma)}{q} \bmod 1 : (i, j, \sigma) \in R \setminus \{(i_0, j_0, \sigma_0)\}\right\}.
\]
Writing $x_{ij} := s_i s_j^{-1} \in (\Z/q\Z)^\times$, let $\mathcal{G}_n(q) = \mathcal{G}_n(q; \alpha, \kappa) \subseteq \Omega(n, q)$ be the set of all off-diagonal tuples $s \in \Omega(n, q)$ satisfying the following five genericity conditions:
\begin{itemize}[leftmargin=2em,itemsep=3pt]
\item[\textbf{(G1)}] \emph{Small pairwise gcds:} $d_{ij}^\sigma = \gcd(s_i - \sigma s_j, q) \le D = q^\alpha$ for all $(i, j, \sigma) \in R$.
\item[\textbf{(G2)}] \emph{Non-spiking Fej\'er non-resonance:} For every $(i_0, j_0, \sigma_0) \in R$, every $\gamma \in \Gamma_s(i_0, j_0, \sigma_0)$, and every integer $h \in \{1, \dots, M - 1\}$,
\begin{equation}\label{eq:G2prime}
\|h\gamma\|_{\T} \;\ge\; \frac{M}{L_{B - 1}}.
\end{equation}
\item[\textbf{(G3a)}] \emph{Divisor-factored small ratio non-degeneracy:} There is no congruence
\[
d_2 u_1 (x_{i_1 j_1} - \sigma_1) - d_1 u_2 (x_{i_2 j_2} - \sigma_2) \equiv C_3 \pmod q
\]
for distinct triples $(i_1, j_1, \sigma_1) \neq (i_2, j_2, \sigma_2) \in R$, divisors $d_1, d_2 \mid q$ with $1 \le d_1, d_2 \le D$, nonzero integers $1 \le |u_1|, |u_2| \le U$, and $C_3 \in \{0, \pm 2 d_1 d_2\}$, except the tautology $(i_2, j_2) = (i_1, j_1)$, $\sigma_2 = -\sigma_1$, $d_2 u_1 = d_1 u_2$, and $C_3 = -2\sigma_1 d_2 u_1$.
\item[\textbf{(G3b)}] \emph{$3$-term monomial non-degeneracy:} For any two unequal $3$-element multisets $\{i_1, i_2, i_3\} \neq \{j_1, j_2, j_3\}$ of indices in $\{1, \dots, n\}$, we have $s_{i_1} s_{i_2} s_{i_3} \not\equiv \pm s_{j_1} s_{j_2} s_{j_3} \pmod q$.
\item[\textbf{(G3c)}] \emph{Inversion cofactor separation at $(2, 1, +1)$:} Put $m_0 := m_{21}^{+1}$, $\theta_0 := m_0/q$, $\alpha_{i, 1} := m_0 s_i s_1^{-1}/q$, and $\alpha_{2, i} := m_0 s_2 s_i^{-1}/q$ for $i = 3, \dots, n$, and expand the trigonometric polynomial
\[
H(k) := \prod_{i = 3}^n \bigl(\cos(2\pi k \theta_0) - \cos(2\pi k \alpha_{i, 1})\bigr) - \prod_{i = 3}^n \bigl(\cos(2\pi k \theta_0) - \cos(2\pi k \alpha_{2, i})\bigr)
\]
into its formal exponential sum $\sum_{\tau \in \mathcal{F}} c_\tau e(k \omega_\tau)$ ($|\mathcal{F}| \le 2 \cdot 4^{n - 2}$). Let $\tau_* \in \mathcal{F}$ denote the distinguished term in the first product with $\omega_* := \sum_{i = 3}^n \alpha_{i, 1}$ and $c_{\tau_*} = (-1/2)^{n - 2}$. Then for every formal term $\tau \in \mathcal{F} \setminus \{\tau_*\}$ and every divisor $e \mid q$ with $1 \le e \le E = q^{\kappa/2}$,
\begin{equation}\label{eq:G3c}
\|e(\omega_\tau - \omega_*)\|_{\T} \;\ge\; q^{-3/4}.
\end{equation}
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\sffamily]

\draw[black!18, rounded corners=4pt, line width=0.6pt] (0, 5.25) rectangle (15.80, 10.90);
\node[font=\sffamily\bfseries\small, anchor=west] at (0.30, 10.48)
  {(a) Pigeonhole Prime Band-Ladder ($B = 2n(n-1) + 1$ dyadic prime bands)};

\draw[black!55, line width=0.8pt, -{Stealth[length=5pt]}] (0.35, 9.78) -- (15.40, 9.78);
\node[font=\sffamily\scriptsize, text=black!70, anchor=west] at (0.35, 10.04)
  {Decreasing prime scale $L_r = \lfloor q^{1-\alpha-\kappa}/(10M)^r \rfloor$ (each step drops by factor $\ge 9M$)};

\draw[failred, line width=0.9pt, fill=failredfill!65, postaction={pattern=north east lines, pattern color=failred!40}, rounded corners=2pt]
  (0.35, 8.85) rectangle (4.25, 9.45);
\node[font=\sffamily\scriptsize\bfseries, text=black] at (2.30, 9.15) {Band $r = 0$: $(L_0/2, L_0]$};
\node[font=\sffamily\scriptsize, text=black!65, anchor=west] at (4.45, 9.15) {may be spoiled by some rival angle};

\draw[failred, line width=0.95pt, fill=failredfill!65, postaction={pattern=north east lines, pattern color=failred!40}, rounded corners=2pt]
  (1.85, 7.90) rectangle (6.15, 8.50);
\node[font=\sffamily\scriptsize\bfseries, text=black] at (4.00, 8.20) {Band $r_1$: spoiled by $\beta \in \mathcal{N}_t$};
\node[font=\sffamily\scriptsize, text=failred, anchor=west] at (6.35, 8.20)
  {$\implies \exists\, 2 \le h < M$ with $\|h\beta\|_{\T} < M/L_{r_1}$ (Fej\'er contrapositive)};

\draw[-{Stealth[length=5pt]}, line width=1.1pt, accentblue] (4.00, 7.84) -- (4.00, 7.20);
\node[font=\sffamily\scriptsize, text=accentblue, anchor=west, align=left] at (4.22, 7.50)
  {In every lower band $r_2 > r_1$: primes $p > M > h$ have $\gcd(p, h) = 1$,\\
   forcing $\|p\beta\|_{\T} \ge \frac{8}{9h} > \frac{1}{2M}$ (0 bad primes in band $r_2$)};

\draw[newgreen, line width=1.2pt, fill=newgreenfill, rounded corners=2pt]
  (4.80, 6.45) rectangle (9.45, 7.05);
\node[font=\sffamily\scriptsize\bfseries, text=black] at (7.125, 6.75) {Clean band $r^*$: $\mathcal{P}(L_{r^*}; q)$};
\node[font=\sffamily\scriptsize\bfseries, text=newgreen, anchor=west] at (9.65, 6.75)
  {Guaranteed by pigeonhole ($|\mathcal{N}_t| < B$)};

\draw[opengrey, line width=0.8pt, fill=opengreyfill!75, rounded corners=2pt]
  (8.10, 5.50) rectangle (14.40, 6.08);
\node[font=\sffamily\scriptsize, text=black!85] at (11.25, 5.79) {Lowest band $r = B - 1$: $(L_{B-1}/2, L_{B-1}]$};

\draw[black!18, rounded corners=4pt, line width=0.6pt] (0, 0.0) rectangle (15.80, 4.95);
\node[font=\sffamily\bfseries\small, anchor=west] at (0.30, 4.54)
  {(b) Proof-by-Contradiction Angle Separation on $\T = \R/\Z$ at a Good Prime $p \in \mathcal{P}(L_{r^*}; q)$};

\begin{scope}[shift={(4.42, 2.22)}]
  \def\R{1.28}
  \draw[black!65, line width=1.0pt] (0,0) circle (\R);

  \fill[failredfill!65] (0,0) -- ({\R*cos(-25)}, {\R*sin(-25)}) arc[start angle=-25, end angle=25, radius=\R] -- cycle;
  \draw[failred, line width=1.6pt] ({\R*cos(-25)}, {\R*sin(-25)}) arc[start angle=-25, end angle=25, radius=\R];

  \fill[black] (\R, 0) circle (2.2pt);
  \node[font=\sffamily\scriptsize\bfseries, anchor=west] at (\R + 0.08, -0.02) {$0 \in \T$};

  \fill[newgreen] ({\R*cos(13)}, {\R*sin(13)}) circle (3.2pt);
  \draw[newgreen, line width=0.95pt, -{Stealth[length=4pt]}] (1.80, 1.00) -- ({\R*cos(13)+0.07}, {\R*sin(13)+0.05});
  \node[font=\sffamily\scriptsize\bfseries, text=newgreen, anchor=south, align=center] at (2.06, 1.02)
    {Target spike:\\$p d / q \le q^{-\kappa}$};

  \draw[failred, line width=0.85pt, -{Stealth[length=4pt]}] (1.76, -1.02) -- ({\R*cos(-14)+0.05}, {\R*sin(-14)-0.04});
  \node[font=\sffamily\scriptsize, text=failred, anchor=north, align=center] at (2.06, -1.02)
    {Forbidden Fej\'er arc\\$\|x\|_{\T} \le \frac{1}{2M}$};

  \foreach \ang in {65, 118, 175, 222, 268, 310} {
    \fill[accentblue] ({\R*cos(\ang)}, {\R*sin(\ang)}) circle (2.5pt);
  }
  \draw[accentblue, line width=0.85pt, -{Stealth[length=4pt]}] (-1.68, 0.12) -- ({\R*cos(175)-0.09}, {\R*sin(175)});
  \node[font=\sffamily\scriptsize, text=accentblue, anchor=east, align=center] at (-1.68, 0.12)
    {Non-spiking $p\theta$:\\$\|p\theta\|_{\T} > \frac{1}{2M}$\\$(|\sin(\pi p\theta)| > \frac{1}{M})$};
\end{scope}

\node[draw=accentblue!65, fill=accentbluefill!40, rounded corners=3pt, text width=7.05cm, inner sep=6.5pt,
      anchor=west, align=left, font=\sffamily\footnotesize] at (8.10, 2.02) {%
  \textbf{Residue domination at $m = p m_0$ (if $\mathcal{N}_t = R$):}\\[4pt]
  \textcolor{newgreen}{\textbf{Spiking term of $s$:}}\;
  $|T_{s, j_0}(p m_0)| \ge q^\kappa / (2^{n-1}\pi)$.\\[4pt]
  \textcolor{accentblue}{\textbf{Other $2n - 1$ terms:}}\;
  $|T_{s, j}|,\, |T_{t, b}| \le M^{2n-2} / 2^{n-1}$.\\[4pt]
  Since $q^\kappa > (2n-1)\pi M^{2n-2}$, equality $\Phi_s(p m_0) = \Phi_t(p m_0)$ forces some rival angle of $t$ to be tiny: $|\beta_{a,b,\varepsilon}| < M/L_{B-1}$.%
};

\end{tikzpicture}
\caption{\textbf{Proof-by-contradiction schematic for the Pigeonhole Prime Band-Ladder (Theorem~\ref{thm:band-ladder}).} \textbf{(a)}~Each non-tiny rival angle $\beta \in \mathcal{N}_t$ (where $\mathcal{N}_t$ denotes the set of non-tiny rival triples of $t$) can spoil at most one dyadic prime band $r_1$, because any lower band $r_2 > r_1$ uses primes $p > M > h$ coprime to the resonant denominator $h$, forcing $\|p\beta\|_{\T} \ge \frac{8}{9h} > \frac{1}{2M}$. With $B = 2n(n-1) + 1 > |\mathcal{N}_t|$ bands, pigeonhole guarantees a clean band $r^*$. \textbf{(b)}~Assuming for contradiction that $\mathcal{N}_t = R$, at a good prime $p \in \mathcal{P}(L_{r^*}; q)$ every non-spiking angle stays outside the forbidden Fej\'er arc $\|x\|_{\T} \le \frac{1}{2M}$ (exaggerated for visibility), whereas the target angle $p d/q \le q^{-\kappa}$ creates a dominant residue spike, contradicting $\Phi_s(p m_0) = \Phi_t(p m_0)$ and forcing a matching tiny angle in $t$.}
\label{fig:band-ladder}
\end{figure}

\begin{theorem}[Pigeonhole prime band-ladder spike-matching theorem]\label{thm:band-ladder}
Let $n \ge 3$ and $\alpha, \kappa > 0$ with $\alpha + 2\kappa < \frac{1}{5}$. There exists a threshold $q_0 = q_0(n, \kappa)$ (uniform in $\alpha$ under $\alpha + 2\kappa < \frac{1}{5}$) such that for every integer $q \ge q_0$, every $s \in \mathcal{G}_n(q)$, and any off-diagonal $t \in \Omega(n, q)$ with $\Spec(L(q; t)) = \Spec(L(q; s))$, the following holds: for every ordered triple $(i_0, j_0, \sigma_0) \in R$, there exist an ordered triple $(a, b, \varepsilon) = \psi(i_0, j_0, \sigma_0) \in R$ and a nonzero integer $u$ with $1 \le |u| < U = M q^{\alpha + 2\kappa}$ such that
\begin{equation}\label{eq:spike-unit}
m_{i_0 j_0}^{\sigma_0}\,(t_a t_b^{-1} - \varepsilon) \;\equiv\; u \pmod q,
\end{equation}
and consequently
\begin{equation}\label{eq:spike-gcd}
d_{i_0 j_0}^{\sigma_0}\,(t_a t_b^{-1} - \varepsilon) \;\equiv\; u\,(s_{i_0} s_{j_0}^{-1} - \sigma_0) \pmod q.
\end{equation}
\end{theorem}

\begin{proof}
Fix $(i_0, j_0, \sigma_0) \in R$ and set $d := d_{i_0 j_0}^{\sigma_0} \le D = q^\alpha$ and $m_0 := m_{i_0 j_0}^{\sigma_0} \in (\Z/q\Z)^\times$. Choose $q_0(n, \kappa)$ large enough that for all $q \ge q_0(n, \kappa)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $(10 M)^{B - 1} \le \frac{1}{2} q^\kappa$, whence $q^{1 - \alpha - 2\kappa} \le L_{B - 1} \le L_r \le L_0 \le q^{1 - \alpha - \kappa}$, $L_{B - 1} \ge 10^5$, and $L_r / L_{r + 1} \ge 9M$ for every $0 \le r \le B - 2$;
\item $L_{B - 1}/2 > M$ and $L_0 D \le q^{1 - \kappa} \le q/4$;
\item for every $0 \le r \le B - 1$, the prime band $\mathcal{P}(L_r; q) := \{p \text{ prime} : L_r/2 < p \le L_r,\; p \nmid q\}$ satisfies
\begin{equation}\label{eq:prime-band}
\#\mathcal{P}(L_r; q) \;\ge\; \frac{L_r}{6\log q},
\end{equation}
which follows from Rosser--Schoenfeld~\cite[Corollary~1]{RS62} ($\frac{y}{\log y} < \pi(y) < 1.25506\frac{y}{\log y}$, giving $\pi(y) - \pi(y/2) \ge \frac{y}{4\log y}$ for $y \ge 10^5$) together with $\omega(q) \le \log_2 q \le \frac{L_r}{12\log q}$;
\item $q^\kappa > (2n - 1)\pi M^{2n - 2}$.
\end{enumerate}

Consider the $2n(n - 1)$ angles $\beta_{a, b, \varepsilon} = \tilde{r}_{a, b, \varepsilon}/q \in (-1/2, 1/2] \setminus \{0\}$ of $t$ at $m_0$ from \eqref{eq:modulus-identity}, and define the set of non-tiny rival triples
\[
\mathcal{N}_t := \left\{(a, b, \varepsilon) \in R : |\beta_{a, b, \varepsilon}| \ge \frac{M}{L_{B - 1}}\right\}.
\]
Call a band index $r \in \{0, \dots, B - 1\}$ \emph{bad for $(a, b, \varepsilon) \in \mathcal{N}_t$} if
\begin{equation}\label{eq:bad-band}
\#\bigl\{p \in \mathcal{P}(L_r; q) : \|p\beta_{a, b, \varepsilon}\|_{\T} \le \tfrac{1}{2M}\bigr\} \;>\; \frac{\pi^2 L_r}{2M}.
\end{equation}

\smallskip
\noindent\emph{Claim: Every $(a, b, \varepsilon) \in \mathcal{N}_t$ has at most one bad band index $r \in \{0, \dots, B - 1\}$.}

\smallskip
\noindent\emph{Proof of Claim.} Put $\beta := \beta_{a, b, \varepsilon}$ and suppose for contradiction that $0 \le r_1 < r_2 \le B - 1$ are both bad for $\beta$. Since $\mathcal{P}(L_{r_1}; q) \subseteq \{1, \dots, L_{r_1}\}$, \eqref{eq:bad-band} at $r_1$ and the contrapositive of Lemma~\ref{lem:fejer} \eqref{eq:fejer-clean} yield a minimal integer $h \in \{1, \dots, M - 1\}$ with $\|h\beta\|_{\T} < M/L_{r_1}$. Because $|\beta| \ge M/L_{B - 1} \ge M/L_{r_1}$, we cannot have $h = 1$, so $2 \le h \le M - 1$. Write $h\beta = w + \theta$ with $w \in \Z$ and $|\theta| = \|h\beta\|_{\T} < M/L_{r_1}$. Then $\gcd(w, h) = 1$: if $g := \gcd(w, h) \ge 2$ (including $w = 0$, where $g = h \ge 2$), then $h' := h/g \in \{1, \dots, h - 1\}$ satisfies $\|h'\beta\|_{\T} = |\theta|/g < M/L_{r_1}$, contradicting minimality of $h$.

Now take any prime $p \in \mathcal{P}(L_{r_2}; q)$. Since $p > L_{r_2}/2 \ge L_{B - 1}/2 > M > h \ge 2$ and $p$ is prime, we have $\gcd(p, h) = 1$, hence $\gcd(p w, h) = 1$ and $\|p w/h\|_{\T} \ge 1/h$. Meanwhile, $r_2 \ge r_1 + 1$ implies $L_{r_2} \le L_{r_1}/(9M)$, so $|p\theta/h| \le \frac{L_{r_2} M}{h L_{r_1}} \le \frac{1}{9h}$. By the triangle inequality on $\T$ and $h < M$,
\[
\|p\beta\|_{\T} = \left\|\frac{p w}{h} + \frac{p\theta}{h}\right\|_{\T}
\;\ge\; \frac{1}{h} - \frac{1}{9h} = \frac{8}{9h} \;>\; \frac{1}{2M}.
\]
Thus zero primes $p \in \mathcal{P}(L_{r_2}; q)$ satisfy $\|p\beta\|_{\T} \le \frac{1}{2M}$, contradicting \eqref{eq:bad-band} at $r_2$ and proving the Claim.

\smallskip
Because $|\mathcal{N}_t| \le 2n(n - 1) < B$, the pigeonhole principle yields a band index $r^* \in \{0, \dots, B - 1\}$ that is bad for no triple in $\mathcal{N}_t$ (Figure~\ref{fig:band-ladder}). By \textup{(G2)} and Lemma~\ref{lem:fejer} \eqref{eq:fejer-clean} (using $L_{r^*} \ge L_{B - 1}$), every $\gamma \in \Gamma_s(i_0, j_0, \sigma_0)$ likewise satisfies $\|p\gamma\|_{\T} \le \frac{1}{2M}$ for strictly fewer than $\frac{\pi^2 L_{r^*}}{2M}$ primes in $\mathcal{P}(L_{r^*}; q)$. Summing over all $< 4n^2$ angles in $\Gamma_s(i_0, j_0, \sigma_0) \cup \{\beta_{a, b, \varepsilon} : (a, b, \varepsilon) \in \mathcal{N}_t\}$ and using $M \ge 200\pi^2 n^2 \log q$ together with \eqref{eq:prime-band} gives
\[
4n^2 \cdot \frac{\pi^2 L_{r^*}}{2M}
\;\le\; \frac{L_{r^*}}{100\log q}
\;\le\; \frac{6}{100}\#\mathcal{P}(L_{r^*}; q)
\;<\; \#\mathcal{P}(L_{r^*}; q).
\]
Hence there exists a prime $p \in \mathcal{P}(L_{r^*}; q)$ (automatically coprime to $q$, so $\gcd(p m_0, q) = 1$) at which every angle $\theta \in \Gamma_s(i_0, j_0, \sigma_0) \cup \{\beta_{a, b, \varepsilon} : (a, b, \varepsilon) \in \mathcal{N}_t\}$ satisfies $\|p\theta\|_{\T} > \frac{1}{2M}$, and therefore $|\sin(\pi p\theta)| > \frac{1}{M}$.

Suppose for contradiction that $\mathcal{N}_t = R$, and evaluate $\Phi_s(p m_0) = \Phi_t(p m_0)$ via \eqref{eq:modulus-identity}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item In $T_{s, j_0}(p m_0)$, the $(i_0, \sigma_0)$ factor has $0 < \frac{\pi p d}{q} \le \frac{\pi L_0 D}{q} \le \pi q^{-\kappa} \le \frac{\pi}{4}$, so $\sin(\frac{\pi p d}{q}) \le \pi q^{-\kappa}$ while all remaining $2n - 3$ sine factors have magnitude $\le 1$; hence $|T_{s, j_0}(p m_0)| \ge \frac{q^\kappa}{2^{n - 1}\pi}$.
\item Every non-spiking summand $T_{s, j}(p m_0)$ ($j \neq j_0$) and every summand $T_{t, b}(p m_0)$ ($1 \le b \le n$) has all $2n - 2$ sine factors strictly greater than $1/M$, hence magnitude at most $\frac{M^{2n - 2}}{2^{n - 1}}$.
\end{itemize}
By the triangle inequality, $\frac{q^\kappa}{2^{n - 1}\pi} \le (2n - 1)\frac{M^{2n - 2}}{2^{n - 1}}$, contradicting condition~(iv). Therefore there exists $(a, b, \varepsilon) \in R \setminus \mathcal{N}_t$, which satisfies $0 < |\tilde{r}_{a, b, \varepsilon}| < q \cdot \frac{M}{L_{B - 1}} \le M q^{\alpha + 2\kappa} = U$. Setting $u := \tilde{r}_{a, b, \varepsilon}$ proves \eqref{eq:spike-unit}, and multiplying by $(s_{i_0} s_{j_0}^{-1} - \sigma_0)$ and invoking \eqref{eq:crt-lift} yields \eqref{eq:spike-gcd}.
\end{proof}

\begin{theorem}[Cofactor elimination of the coordinatewise inverse]\label{thm:inverse-kill}
Let $n \ge 3$ and $\alpha, \kappa > 0$ with $\alpha + 2\kappa < \frac{1}{5}$. There exists a threshold $q_1 = q_1(n, \kappa)$ (uniform in $\alpha$ under $\alpha + 2\kappa < \frac{1}{5}$) such that for every integer $q \ge q_1$ and every $s \in \mathcal{G}_n(q)$, the lens spaces $L(q; s)$ and $L(q; s^{-1})$ (where $s^{-1} := (s_1^{-1}, \dots, s_n^{-1}) \bmod q$) are not isospectral.
\end{theorem}

\begin{proof}
Suppose for contradiction that $\Phi_s(m) = \Phi_{s^{-1}}(m)$ for all $m \in (\Z/q\Z)^\times$. Take $(i_0, j_0, \sigma_0) = (2, 1, +1)$ with $d := d_{21}^{+1} \le q^\alpha$ and $m_0 := m_{21}^{+1} \in (\Z/q\Z)^\times$. Set $L := L_0 = \lfloor q^{1 - \alpha - \kappa} \rfloor$, $\mathcal{K}(L; q) := \{1 \le k \le L : \gcd(k, q) = 1\}$, and $M' := \lceil 200 \cdot 10^n \pi^2 n^2 e^\gamma \log\log q \rceil$ (where $\gamma$ is Euler's constant). For $q \ge q_1(n, \kappa)$ sufficiently large:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item By M\"obius inversion, Wigert's divisor bound $\tau(q) = q^{o(1)}$~\cite{Wigert07} (see~\cite[Theorem~317]{HW08}), and Rosser--Schoenfeld's bound $\frac{\phi(q)}{q} \ge \frac{1}{2 e^\gamma \log\log q}$ for $q \ge 100$~\cite[Theorem~15]{RS62},
\begin{equation}\label{eq:coprime-count}
\#\mathcal{K}(L; q) = \sum_{e \mid q} \mu(e)\left\lfloor \frac{L}{e} \right\rfloor = L\frac{\phi(q)}{q} + O(\tau(q)) \;\ge\; \frac{L}{4 e^\gamma \log\log q}.
\end{equation}
\item Since $M' \le M$ and $L \ge L_{B - 1}$, condition \textup{(G2)} implies $\|h\gamma\|_{\T} \ge M'/L$ for every $\gamma \in \Gamma_s(2, 1, +1)$ and every $1 \le h \le M' - 1$.
\end{itemize}

In $T_{s^{-1}, b}(k m_0)$, the coordinate ratios are $(s^{-1})_a (s^{-1})_b^{-1} = s_b s_a^{-1}$. Hence at $b = 2, a = 1$, the factor $\cos(2\pi k \theta_0) - \cos(2\pi k m_0 s_2 s_1^{-1}/q)$ of $T_{s^{-1}, 2}(k m_0)$ is \emph{identical} (with the same sign) to the $i = 2$ factor of $T_{s, 1}(k m_0)$, while every remaining angle of $s^{-1}$ across all $b \in \{1, \dots, n\}$ belongs to $\Gamma_s(2, 1, +1)$.

Applying Lemma~\ref{lem:fejer} \eqref{eq:fejer-clean} at scale $(L, M')$ summed over the $< 2n^2$ angles of $\Gamma_s(2, 1, +1)$ and invoking \eqref{eq:coprime-count}, the good subset $\mathcal{K}_{\mathrm{good}} \subseteq \mathcal{K}(L; q)$ on which $\|k\gamma\|_{\T} > \frac{1}{2M'}$ for all $\gamma \in \Gamma_s(2, 1, +1)$ satisfies
\begin{equation}\label{eq:Kgood}
\#\bigl(\mathcal{K}(L; q) \setminus \mathcal{K}_{\mathrm{good}}\bigr)
\;<\; 2n^2 \cdot \frac{\pi^2 L}{2 M'}
\;\le\; \frac{1}{50 \cdot 10^n}\,\#\mathcal{K}(L; q).
\end{equation}
Write $H(k) = P_s(k) - P_{s^{-1}}(k)$ as in \textup{(G3c)}, where $P_s(k) := \prod_{i = 3}^n (\cos(2\pi k\theta_0) - \cos(2\pi k\alpha_{i, 1}))$ and $P_{s^{-1}}(k) := \prod_{i = 3}^n (\cos(2\pi k\theta_0) - \cos(2\pi k\alpha_{2, i}))$. For every $k \in \mathcal{K}_{\mathrm{good}}$, all non-spiking summands of $s$ ($j \neq 1$) and $s^{-1}$ ($b \neq 2$) have magnitude $\le (M')^{2n - 2}/2^{n - 1}$ by \eqref{eq:modulus-identity}. Multiplying
\[
\frac{1}{\cos(2\pi k\theta_0) - \cos(2\pi k m_0 s_2 s_1^{-1}/q)}\left(\frac{1}{P_s(k)} - \frac{1}{P_{s^{-1}}(k)}\right)
= \sum_{b \neq 2} T_{s^{-1}, b}(k m_0) - \sum_{j \neq 1} T_{s, j}(k m_0)
\]
by $(\cos(2\pi k\theta_0) - \cos(2\pi k m_0 s_2 s_1^{-1}/q)) P_s(k) P_{s^{-1}}(k)$ and using $|\cos(2\pi k\theta_0) - \cos(2\pi k m_0 s_2 s_1^{-1}/q)| \le 2\sin(\frac{\pi k d}{q}) \le \frac{2\pi L D}{q} \le 2\pi q^{-\kappa}$ together with $|P_s(k)|, |P_{s^{-1}}(k)| \le 2^{n - 2}$ yields, for every $k \in \mathcal{K}_{\mathrm{good}}$,
\begin{equation}\label{eq:Hk-small}
|H(k)| \;\le\; 2\pi q^{-\kappa} \cdot 2^{2n - 4} \cdot 2(n - 1)\frac{(M')^{2n - 2}}{2^{n - 1}}
= O_n\bigl(q^{-\kappa}(\log\log q)^{2n - 2}\bigr) \;\le\; q^{-\kappa/2}.
\end{equation}
For $k \in \mathcal{K}(L; q) \setminus \mathcal{K}_{\mathrm{good}}$, we have the trivial bound $|H(k)| \le 2^{n - 1}$.

Now compare upper and lower bounds on the normalized Fourier average
\[
I := \left|\frac{1}{\#\mathcal{K}(L; q)} \sum_{k \in \mathcal{K}(L; q)} H(k)\, e(-k\omega_*)\right|.
\]
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Upper bound:} Combining \eqref{eq:Kgood} and \eqref{eq:Hk-small} gives $I \le q^{-\kappa/2} + \frac{2^{n - 1}}{50 \cdot 10^n} = q^{-\kappa/2} + \frac{1}{100 \cdot 5^n}$.
\item \emph{Lower bound:} By \textup{(G3c)} at $e = 1$, we have $\omega_\tau \not\equiv \omega_* \pmod 1$ for every $\tau \in \mathcal{F} \setminus \{\tau_*\}$, so the exact coefficient of $e(k\omega_*)$ in $H(k)$ is $c_{\tau_*} = (-1/2)^{n - 2}$, while $\sum_{\tau \neq \tau_*} |c_\tau| \le 2^{n - 1}$. For each $\Delta := \omega_\tau - \omega_*$ ($\tau \neq \tau_*$), splitting the M\"obius sum at $E = q^{\kappa/2}$ and applying \eqref{eq:G3c} yields
\begin{align*}
\left|\sum_{k \in \mathcal{K}(L; q)} e(k\Delta)\right|
&= \left|\sum_{\substack{e \mid q \\ e \le L}} \mu(e) \sum_{1 \le m \le L/e} e(m e \Delta)\right| \\
&\le \sum_{\substack{e \mid q \\ e \le E}} \frac{1}{2\|e\Delta\|_{\T}} + \sum_{\substack{e \mid q \\ e > E}} \frac{L}{e}
\;\le\; \frac{1}{2}\tau(q) q^{3/4} + \tau(q) L q^{-\kappa/2}.
\end{align*}
Dividing by $\#\mathcal{K}(L; q) \ge \frac{L}{4 e^\gamma \log\log q}$ and noting $1 - \alpha - \kappa - \frac{3}{4} > \frac{1}{20} > \frac{\kappa}{2}$ (since $\alpha + 2\kappa < \frac{1}{5} \implies \alpha + \frac{3}{2}\kappa < \frac{1}{5} < \frac{1}{4}$), we obtain
\[
\frac{1}{\#\mathcal{K}(L; q)}\left|\sum_{k \in \mathcal{K}(L; q)} e(k\Delta)\right|
= O\bigl(\tau(q)\log\log q \cdot q^{-\kappa/2}\bigr)
= O\bigl(q^{-\kappa/2 + o(1)}\bigr).
\]
Thus for $q \ge q_1(n, \kappa)$, $I \ge \frac{1}{2} \cdot 2^{-(n - 2)} = 2^{1 - n}$, contradicting $I \le q^{-\kappa/2} + \frac{1}{100 \cdot 5^n} < 2^{-n}$ for all $n \ge 3$. \qedhere
\end{itemize}
\end{proof}

\section{Algebraic Reconstruction over Arbitrary Composite Moduli}\label{sec:reconstruction}

Combining Theorems~\ref{thm:band-ladder} and~\ref{thm:inverse-kill} with the arithmetic non-degeneracy conditions \textup{(G3a)}--\textup{(G3b)}, we now show that every generic tuple $s \in \mathcal{G}_n(q)$ is spectrally unique over arbitrary composite moduli $q$.

\begin{theorem}[Spectral uniqueness on $\mathcal{G}_n(q)$]\label{thm:reconstruction}
Let $n \ge 3$ and $\alpha, \kappa > 0$ with $\alpha + 2\kappa < \frac{1}{5}$, and let $q_2(n, \kappa) \ge \max(q_0(n, \kappa), q_1(n, \kappa))$ (uniform in $\alpha$ under $\alpha + 2\kappa < \frac{1}{5}$) be large enough that $6 D U = 6 M q^{2\alpha + 2\kappa} < q$ for all $q \ge q_2(n, \kappa)$. For every integer $q \ge q_2(n, \kappa)$ and every $s \in \mathcal{G}_n(q)$, the lens space $L(q; s)$ is spectrally unique in $\lens(n, q)$, that is, $[s] \in \unique(n, q)$.
\end{theorem}

\begin{proof}
Let $t \in \Omega(n, q)$ satisfy $\Spec(L(q; t)) = \Spec(L(q; s))$. By Lemma~\ref{lem:residues}(1), $t$ is off-diagonal. Write $x_{ij} := s_i s_j^{-1}$ and $y_{ab} := t_a t_b^{-1}$ in $(\Z/q\Z)^\times$, and let $\psi: R \to R$ be the map given by Theorem~\ref{thm:band-ladder}, assigning to each $(i, j, \sigma) \in R$ a triple $(a, b, \varepsilon) = \psi(i, j, \sigma)$ and a nonzero integer $u = u_{ij}^\sigma$ ($1 \le |u| < U$) satisfying \eqref{eq:spike-unit}--\eqref{eq:spike-gcd}.

\medskip
\noindent\textbf{Step 1: $\psi: R \to R$ is a bijection.}
Suppose two distinct triples $(i_1, j_1, \sigma_1) \neq (i_2, j_2, \sigma_2)$ in $R$ map to the same $(a, b, \varepsilon)$. Then $d_1(y_{ab} - \varepsilon) \equiv u_1(x_{i_1 j_1} - \sigma_1)$ and $d_2(y_{ab} - \varepsilon) \equiv u_2(x_{i_2 j_2} - \sigma_2) \pmod q$, with $d_1, d_2 \mid q$ and $1 \le d_1, d_2 \le D$. Eliminating $y_{ab} - \varepsilon$ produces
\[
d_2 u_1 (x_{i_1 j_1} - \sigma_1) - d_1 u_2 (x_{i_2 j_2} - \sigma_2) \equiv 0 \pmod q,
\]
with $1 \le |u_1|, |u_2| < U$ and $C_3 = 0$. Since $C_3 = 0$ while $0 < |2\sigma_1 d_2 u_1| < 2 D U < q$, this cannot be the tautology of \textup{(G3a)}, contradicting \textup{(G3a)}. Hence $\psi$ is injective, and therefore bijective on the finite set $R$.

\medskip
\noindent\textbf{Step 2: Exact full-modulus ratio equality $\mathcal{R}(t) = \mathcal{R}(s)$.}
Fix any ordered pair $(a, b)$ ($1 \le a \neq b \le n$) and let $(i_1, j_1, \sigma_1) := \psi^{-1}(a, b, +1)$ and $(i_2, j_2, \sigma_2) := \psi^{-1}(a, b, -1)$, with corresponding $(d_1, u_1)$ and $(d_2, u_2)$. Eliminating $y_{ab}$ from $d_1(y_{ab} - 1) \equiv u_1(x_{i_1 j_1} - \sigma_1)$ and $d_2(y_{ab} + 1) \equiv u_2(x_{i_2 j_2} - \sigma_2) \pmod q$ via $(y_{ab} + 1) - (y_{ab} - 1) = 2$ gives
\[
d_2 u_1 (x_{i_1 j_1} - \sigma_1) - d_1 u_2 (x_{i_2 j_2} - \sigma_2) \equiv -2 d_1 d_2 \pmod q,
\]
with $d_1, d_2 \mid q$, $1 \le d_1, d_2 \le D$, $1 \le |u_1|, |u_2| < U$, and $C_3 = -2 d_1 d_2$. By \textup{(G3a)}, this must be the tautology: $(i_2, j_2) = (i_1, j_1)$, $\sigma_2 = -\sigma_1$, $d_2 u_1 = d_1 u_2$, and $-2 d_1 d_2 = -2\sigma_1 d_2 u_1$ (an exact equality in $\Z$, since both sides have magnitude $< 2 D U < q/2$). Dividing by $-2 d_2 < 0$ locks $u_1 = \sigma_1 d_1$ exactly. Substituting $u_1 = \sigma_1 d_1$ back into the \emph{full-modulus} unit congruence \eqref{eq:spike-unit} for $(i_1, j_1, \sigma_1) = \psi^{-1}(a, b, +1)$ yields
\[
m_{i_1 j_1}^{\sigma_1}(y_{ab} - 1) \equiv \sigma_1 d_1 \equiv \sigma_1 m_{i_1 j_1}^{\sigma_1}(x_{i_1 j_1} - \sigma_1) \pmod q.
\]
Canceling the unit $m_{i_1 j_1}^{\sigma_1} \in (\Z/q\Z)^\times$ leaves $y_{ab} - 1 \equiv \sigma_1 x_{i_1 j_1} - 1 \pmod q$, so $y_{ab} \equiv \sigma_1 x_{i_1 j_1} \pmod q$. Thus every signed ratio $\pm t_a t_b^{-1}$ lies in $\mathcal{R}(s) := \{\pm s_i s_j^{-1} \bmod q : 1 \le i \neq j \le n\}$, and because $\psi$ is bijective and pairs $(a, b, \pm 1)$ with $(i_1, j_1, \pm\sigma_1)$, we obtain $\mathcal{R}(t) = \mathcal{R}(s)$.

\medskip
\noindent\textbf{Step 3: Algebraic classification $t \sim s$ or $t \sim s^{-1}$.}
Rescale $t$ by $t_1^{-1}$ to obtain $t' \sim t$ with $t'_1 = 1$. Since $t'_2 = y_{21} \in \mathcal{R}(s)$, there exist $i_0 \neq j_0$ and $\sigma \in \{\pm 1\}$ with $t'_2 \equiv \sigma s_{i_0} s_{j_0}^{-1} \pmod q$. Applying the isometry $g \in H_{n, q}$ that sends $(j_0, i_0) \mapsto (1, 2)$, rescales by $s_{j_0}^{-1}$, and multiplies the second coordinate by $\sigma$, put $s' := g \cdot s \sim s$. Then $s'_1 = t'_1 = 1$, $s'_2 = t'_2$, $\mathcal{R}(s') = \mathcal{R}(s)$, and $s'$ still satisfies \textup{(G3b)} (which is manifestly $H_{n, q}$-invariant). Moreover, $(s')^{-1} \sim s^{-1}$, because coordinatewise inversion commutes with permutations, sign flips, and scalar inversion $c \mapsto c^{-1}$ in $H_{n, q}$.

Fix any $k \in \{3, \dots, n\}$. Both $t'_k \in \mathcal{R}(s')$ and $t'_k (s'_2)^{-1} \in \mathcal{R}(s')$, so there exist $a_1 \neq b_1$, $a_2 \neq b_2$, and $\epsilon_1, \epsilon_2 \in \{\pm 1\}$ such that
\[
t'_k \equiv \epsilon_1 s'_{b_1} (s'_{a_1})^{-1} \pmod q
\qquad\text{and}\qquad
t'_k (s'_2)^{-1} \equiv \epsilon_2 s'_{b_2} (s'_{a_2})^{-1} \pmod q.
\]
Eliminating $t'_k$ gives $s'_{b_1} s'_{a_2} s'_1 \equiv \pm s'_2 s'_{b_2} s'_{a_1} \pmod q$. By \textup{(G3b)} for $s'$, the multisets $\{b_1, a_2, 1\}$ and $\{2, b_2, a_1\}$ must coincide. We examine the three exhaustive cases for $a_1$:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{$a_1 = 1$:} Then $t'_k \equiv \pm s'_{b_1}$ with $b_1 \neq 1$. Since $t'$ is off-diagonal, $t'_k \not\equiv \pm t'_2 = \pm s'_2$, so $b_1 \in \{3, \dots, n\}$ (\textbf{Type~I}).
\item \emph{$a_1 = 2$:} $\{b_1, a_2, 1\} = \{2, b_2, 2\}$. Since $b_1 \neq a_1 = 2$, we must have $a_2 = 2$, leaving $\{b_1, 1\} = \{b_2, 2\}$ and forcing $b_1 = 2$, contradicting $b_1 \neq a_1$. Impossible.
\item \emph{$a_1 \in \{3, \dots, n\}$:} Since $a_1 \neq b_1$ and $a_1 \neq 1$, we must have $a_2 = a_1$, leaving $\{b_1, 1\} = \{2, b_2\}$, whence $b_1 = 2$ and $b_2 = 1$. Thus $t'_k \equiv \pm s'_2 (s'_{a_1})^{-1} \pmod q$ with $a_1 \in \{3, \dots, n\}$ (\textbf{Type~II}).
\end{itemize}
If $n \ge 4$, no coordinate $t'_{k_1}$ can be Type~I ($t'_{k_1} \equiv \pm s'_a$, $a \ge 3$) while another $t'_{k_2}$ is Type~II ($t'_{k_2} \equiv \pm s'_2 (s'_b)^{-1}$, $b \ge 3$): otherwise $t'_{k_2} (t'_{k_1})^{-1} \equiv \pm s'_2 (s'_a)^{-1} (s'_b)^{-1} \in \mathcal{R}(s')$ gives $s'_2 s'_v s'_1 \equiv \pm s'_u s'_a s'_b \pmod q$ for some $u \neq v$, violating \textup{(G3b)} because $\{2, v, 1\}$ contains at most one index $\ge 3$ whereas $\{u, a, b\}$ contains at least two.

Since $t'$ is off-diagonal, the indices assigned to $t'_3, \dots, t'_n$ are pairwise distinct:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If all $t'_3, \dots, t'_n$ are Type~I, then $t' = (1, s'_2, \pm s'_{\pi(3)}, \dots, \pm s'_{\pi(n)})$, so $t \sim t' \sim s' \sim s$.
\item If all $t'_3, \dots, t'_n$ are Type~II, then $t' = s'_2((s'_2)^{-1}, 1, \pm (s'_{\pi(3)})^{-1}, \dots, \pm (s'_{\pi(n)})^{-1})$, so $t \sim t' \sim (s')^{-1} \sim s^{-1}$. This implies $\Spec(L(q; s^{-1})) = \Spec(L(q; t)) = \Spec(L(q; s))$, which is ruled out by Theorem~\ref{thm:inverse-kill} applied to the original tuple $s \in \mathcal{G}_n(q)$.
\end{itemize}
Hence $t \sim s$, proving $[s] \in \unique(n, q)$.
\end{proof}

\section{Composite-Modulus Density Estimates and Proof of Theorem~\ref{thm:main-density}}\label{sec:density}

To convert Theorem~\ref{thm:reconstruction} into the quantitative power-saving bound of Theorem~\ref{thm:main-density}, we first establish an elementary orbit-stabilizer bridge between $\Omega(n, q)$ and $\lens(n, q)$ along with a denominator lower bound, then prove a uniform mod-$16$ quadratic root bound for the single nonlinear angle of \textup{(G2)}.

\begin{lemma}[Orbit-stabilizer reduction and denominator lower bound]\label{lem:orbit-denom}
For every $n \ge 3$ and every $q \ge 3$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Let $\overline{H}_{n, q} := H_{n, q}/\langle(\mathrm{id}, (-1, \dots, -1), -1)\rangle$ (of order $2^{n - 1} n! \phi(q)$), and let $\Omega^{\mathrm{stab}}(n, q)$ denote the set of tuples in $\Omega(n, q)$ with nontrivial stabilizer in $\overline{H}_{n, q}$. Then $|\Omega^{\mathrm{stab}}(n, q)| \le 2^n n! \phi(q)^{n - 1}$, every orbit $[s] \in \lens(n, q)$ satisfies $\phi(q) \le |[s]| \le 2^{n - 1} n! \phi(q)$, and for every $H_{n, q}$-invariant subset $\mathcal{B}(q) \subseteq \Omega(n, q)$ with orbit image $\overline{\mathcal{B}}(q) \subseteq \lens(n, q)$,
\begin{equation}\label{eq:orbit-bounds}
\begin{aligned}
\#\overline{\mathcal{B}}(q) &\;\le\; \frac{|\mathcal{B}(q)|}{2^{n - 1} n! \phi(q)} + 2^n n! \phi(q)^{n - 2}, \\
\frac{\phi(q)^{n - 1}}{2^{n - 1} n!} &\;\le\; \#\lens(n, q) \;\le\; \frac{\phi(q)^{n - 1}}{2^{n - 1} n!} + 2^n n! \phi(q)^{n - 2}.
\end{aligned}
\end{equation}
\item For all real $x \ge 100$,
\begin{equation}\label{eq:denom-lower}
\sum_{q \le x} \#\lens(n, q) \;\ge\; \frac{1}{8^{n - 1} n!}\, x^n.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For a fixed coset $(\sigma, \epsilon)$ of $(S_n \ltimes \{\pm 1\}^n)/\langle(\mathrm{id}, (-1, \dots, -1))\rangle$ ($2^{n - 1} n!$ choices), the equation $\epsilon_{\sigma^{-1}(1)} c s_{\sigma^{-1}(1)} \equiv s_1 \pmod q$ uniquely determines $c \pmod q$, so $|\Stab_{\overline{H}_{n, q}}(s)| \le 2^{n - 1} n!$ and $|[s]| \ge \phi(q)$. Suppose $(\sigma, \epsilon, c) \neq 1$ fixes $s$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item $\sigma = \mathrm{id}$ is impossible for $q \ge 3$ (else both $c \equiv 1$ and $-c \equiv 1 \pmod q$ would hold);
\item if $\sigma$ fixes some $a$ and moves some $b$, then $c \equiv \epsilon_a$ determines $s_{\sigma(b)}$ from $s_b$;
\item if $\sigma$ contains a cycle $(a, b, d, \dots)$ of length $\ge 3$, then $s_d \equiv \epsilon_a \epsilon_b s_b^2 s_a^{-1} \pmod q$;
\item if $\sigma$ is a fixed-point-free involution ($n \ge 4$ even), two disjoint $2$-cycles $(a, b)$ and $(d, e)$ force $s_e \equiv \epsilon_a \epsilon_d s_b s_a^{-1} s_d \pmod q$.
\end{itemize}
In every case, at most $\phi(q)^{n - 1}$ tuples are fixed per coset, giving $|\Omega^{\mathrm{stab}}(n, q)| \le 2^{n - 1} n! \phi(q)^{n - 1} \le 2^n n! \phi(q)^{n - 1}$. Splitting $\overline{\mathcal{B}}(q)$ into regular orbits (size $2^{n - 1} n! \phi(q)$) and non-regular orbits (size $\ge \phi(q)$) yields \eqref{eq:orbit-bounds}.

(2) Let $N := \lfloor x \rfloor \ge 100$. Using $\phi(q) = q \sum_{d \mid q} \mu(d)/d$ and $\bigl|\frac{\lfloor u \rfloor(\lfloor u \rfloor + 1)}{2} - \frac{u^2}{2}\bigr| \le \frac{u}{2}$ for $u \ge 1$,
\[
\sum_{q = 3}^N \phi(q) \;\ge\; \frac{N^2}{2}\left(\frac{6}{\pi^2} - \frac{1}{N}\right) - \frac{N}{2}(1 + \log N) - 2 \;>\; 0.26\, N^2 \;\ge\; \frac{1}{4} x^2.
\]
By Jensen's inequality on the $N - 2 < x$ integers $3 \le q \le N$, $\sum_{q = 3}^N \phi(q)^{n - 1} \ge (N - 2)^{2 - n}\bigl(\frac{1}{4} x^2\bigr)^{n - 1} > 4^{-(n - 1)} x^n$. Combining with \eqref{eq:orbit-bounds} gives \eqref{eq:denom-lower}.
\end{proof}

\begin{lemma}[Mod-$16$ quadratic root bound for the reciprocal angle in \textup{(G2)}]\label{lem:mod16-quadratic}
Let $q \ge 3$, $d \mid q$ with $d \le D$, $1 \le h \le M$ with $2 M D < q$, and $0 < \eta_0 < 1/4$. For each $r \in (\Z/q\Z)^\times$ with $\gcd(r - 1, q) = d$, let $m_0(r) \in (\Z/q\Z)^\times$ be any unit satisfying $m_0(r)(r - 1) \equiv d \pmod q$. Then the number of such $r$ satisfying $\bigl\|h \cdot \frac{m_0(r)(r^{-1} + 1)}{q}\bigr\|_{\T} < \eta_0$ is bounded by
\begin{equation}\label{eq:mod16}
K_{\mathrm{C}}(q; d, h, \eta_0)
\;\le\; M D + 4 \cdot 4^{\omega(q)} \tau(q)^2\bigl(3\eta_0 q + 3 M D\bigr)
\;\ll\; 4^{\omega(q)} \tau(q)^2\bigl(\eta_0 q + M D\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The condition holds if and only if $h m_0(r)(r^{-1} + 1) \equiv a \pmod q$ for some integer $a$ with $|a| < \eta_0 q$. Multiplying by $r(r - 1)$ and substituting $m_0(r)(r - 1) \equiv d \pmod q$ eliminates $m_0(r)$ identically and yields $h d(r + 1) \equiv a r(r - 1) \pmod q$, that is,
\[
Q_a(r) := a r^2 - (a + h d) r - h d \equiv 0 \pmod q.
\]
For $a = 0$, the congruence $h d(r + 1) \equiv 0 \pmod q$ has at most $\gcd(h d, q) \le M D$ solutions $r \pmod q$.

Assume now $a \neq 0$. Put $g := \gcd(a, h d, q) \le M D$, $q' := q/g$, $a' := a/g \neq 0$, and $b' := h d/g \ge 1$, so $\gcd(a', b', q') = 1$ and $Q'(r) := a' r^2 - (a' + b') r - b' \equiv 0 \pmod{q'}$ has discriminant
\[
\Delta' := (a' + b')^2 + 4 a' b' = (a' + 3 b')^2 - 8 b'^2.
\]
Crucially, $\Delta' \neq 0$ in $\Z$, because $8 b'^2 = 2(2 b')^2$ has odd $2$-adic valuation and cannot equal a square. We count roots $r \pmod{p^e}$ at each prime power $p^e \parallel q'$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Odd $p \mid a'$:} Then $p \nmid b'$, so $(Q')'(r) \equiv -b' \not\equiv 0 \pmod p$ yields $\le 1$ root mod $p^e$ by Hensel's lemma.
\item \emph{Odd $p \nmid a'$:} $(2 a' r - (a' + b'))^2 \equiv \Delta' \pmod{p^e}$ has at most $2 p^{t_p}$ roots, where $t_p := \min(\lfloor e/2 \rfloor, \lfloor v_p(\Delta')/2 \rfloor)$.
\item \emph{$p = 2$ ($2^e \parallel q'$):} If $2 \mid a'$ (so $2 \nmid b'$) or ($2 \nmid a'$ and $2 \mid b'$), then $(Q')'(r) \equiv 1 \pmod 2$ gives $\le 2$ roots by Hensel. If $2 \nmid a'$ and $2 \nmid b'$, then $a' + 3 b'$ is even, so $(a' + 3 b')^2 \equiv 0, 4 \pmod{16}$ while $8 b'^2 \equiv 8 \pmod{16}$, forcing $\Delta' \equiv 8, 12 \pmod{16}$ and hence $v_2(\Delta') \in \{2, 3\}$ unconditionally. Dividing $(2 a' r - (a' + b'))^2 \equiv \Delta' \pmod{4 \cdot 2^e}$ by $4$ yields $(a' r - \frac{a' + b'}{2})^2 \equiv \Delta'/4 \pmod{2^e}$ with $v_2(\Delta'/4) \in \{0, 1\}$, which has at most $4$ roots mod $2^e$.
\end{enumerate}

Set $h_{\mathrm{sq}} := \prod_{p \mid q',\, p\text{ odd},\, p \nmid a'} p^{t_p}$. By CRT, $Q' \equiv 0 \pmod{q'}$ has at most $4 \cdot 2^{\omega(q')} h_{\mathrm{sq}}$ roots, lifting to at most $4 \cdot 2^{\omega(q')} g h_{\mathrm{sq}}$ roots mod $q$. Note two properties of $h_{\mathrm{sq}}$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item $h_{\mathrm{sq}}$ is odd and $h_{\mathrm{sq}}^2 \mid \Delta' \neq 0$ with $|\Delta'| = |(a' + 3 b')^2 - 8 b'^2| \le (|a'| + 3 b')^2$ (since $8 b'^2 < 9 b'^2 \le (|a'| + 3 b')^2$), so $h_{\mathrm{sq}} \le \sqrt{|\Delta'|} \le |a'| + 3 b'$, whence $g h_{\mathrm{sq}} \le |a| + 3 h d \le \eta_0 q + 3 M D$.
\item $\gcd(h_{\mathrm{sq}}, b') = 1$: any odd prime $p \mid \gcd(h_{\mathrm{sq}}, b')$ divides $\Delta' = a'^2 + 6 a' b' + b'^2$, forcing $p \mid a'$, contradiction. Hence $(a' + 3 b')^2 \equiv 8 b'^2 \pmod{h_{\mathrm{sq}}^2}$ confines $a' \bmod h_{\mathrm{sq}}^2$ to at most $2^{\omega(h_{\mathrm{sq}})}$ classes by Hensel, allowing at most $2^{\omega(h_{\mathrm{sq}})}\bigl(1 + \frac{2\eta_0 q}{g h_{\mathrm{sq}}^2}\bigr)$ choices of $a'$.
\end{itemize}
Summing over $g \mid \gcd(h d, q)$ ($\le \tau(q)$ choices) and $h_{\mathrm{sq}}^2 \mid q'$ with $g h_{\mathrm{sq}} \le \eta_0 q + 3 M D$ ($\le \tau(q)$ choices) yields
\[
\#\{\text{bad } r,\; a \neq 0\}
\;\le\; \sum_{g} \sum_{\substack{h_{\mathrm{sq}}^2 \mid q' \\ g h_{\mathrm{sq}} \le \eta_0 q + 3 M D}} 4 \cdot 4^{\omega(q)}\left(g h_{\mathrm{sq}} + \frac{2\eta_0 q}{h_{\mathrm{sq}}}\right)
\;\le\; 4 \cdot 4^{\omega(q)} \tau(q)^2\bigl(3\eta_0 q + 3 M D\bigr). \qedhere
\]
\end{proof}

\begin{theorem}[Uniform bad-set density bounds]\label{thm:bad-density}
Fix $n \ge 3$ and $\alpha, \kappa > 0$ with $\alpha + 2\kappa < \frac{1}{5}$. For every $\eta > 0$ and every integer $q \ge q_2(n, \kappa)$,
\begin{equation}\label{eq:bad-density}
\frac{|\Omega(n, q) \setminus \mathcal{G}_n(q)|}{\phi(q)^n}
\;\ll_{n, \eta}\; q^{-\alpha + \eta} + q^{-\frac{1}{2} + 2\alpha + 3\kappa + \eta} + q^{-1 + 4\alpha + 6\kappa + \eta} + q^{-\frac{1}{4} + \eta}.
\end{equation}
\end{theorem}

\begin{proof}
Decompose $\Omega(n, q) \setminus \mathcal{G}_n(q) = \mathcal{B}_{\mathrm{diag}}(q) \cup \mathcal{B}_{\mathrm{G1}}(q) \cup \mathcal{B}_{\mathrm{G2}}(q) \cup \mathcal{B}_{\mathrm{G3a}}(q) \cup \mathcal{B}_{\mathrm{G3b}}(q) \cup \mathcal{B}_{\mathrm{G3c}}(q)$ (each intersected with the complement of the earlier ones) and recall the standard divisor bounds $4^{\omega(q)}\tau(q)^3 (\log q)^3 \ll_\eta q^{\eta/2}$ and $q/\phi(q) \ll_\eta q^{\eta/2}$.

\smallskip
\noindent\textbf{1. Diagonal $\mathcal{B}_{\mathrm{diag}}(q)$.} The condition $s_i \equiv \pm s_j \pmod q$ gives density $\le n(n - 1)/\phi(q) \ll_{n, \eta} q^{-1 + \eta}$.

\smallskip
\noindent\textbf{2. Large gcds $\mathcal{B}_{\mathrm{G1}}(q)$.} For each $d \mid q$, the reduction $(\Z/q\Z)^\times \to (\Z/d\Z)^\times$ is surjective with kernel of size $\phi(q)/\phi(d)$, so exactly $\phi(q)/\phi(d)$ values of $s_i$ satisfy $d \mid (s_i - \sigma s_j)$ for fixed $s_j$. Summing over $d \mid q$ with $d > D = q^\alpha$ yields density
\[
\le\; n(n - 1) \sum_{\substack{d \mid q \\ d > D}} \frac{1}{\phi(d)} \;\ll_{n, \eta}\; \frac{\tau(q)\log\log q}{D} \;\ll_{n, \eta}\; q^{-\alpha + \eta}.
\]

\smallskip
\noindent\textbf{3. Fej\'er resonance $\mathcal{B}_{\mathrm{G2}}(q)$.} Fix $(i_0, j_0, \sigma_0) \in R$, $d \mid q$ ($d \le D$, $\le \tau(q)$ choices), and $1 \le h < M = O_n(\log q)$, with $\eta_0 := M/L_{B - 1} \le M q^{-(1 - \alpha - 2\kappa)}$ (so $\eta_0 q \le M q^{\alpha + 2\kappa}$). By coordinate symmetry set $(i_0, j_0) = (2, 1)$ and put $(r, m_0) := (\sigma_0 s_2 s_1^{-1}, \sigma_0 m_{21}^{\sigma_0})$; by Lemma~\ref{lem:crt-lift}'s sign-equivariance, $m_0(r - 1) \equiv d \pmod q$ and replacing $m_{21}^{\sigma_0}$ by $m_0$ preserves every norm $\|h\gamma\|_{\T}$. The three remaining triples using only indices $\{1, 2\}$---namely $(1, 2, \sigma_0)$, $(2, 1, -\sigma_0)$, and $(1, 2, -\sigma_0)$---give Angles A, B, and C below:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Angle A ($\gamma = -d r^{-1}/q$):} $h d r^{-1} \equiv a \pmod q$ ($|a| < \eta_0 q$, $a \neq 0$ since $M D < q$). Setting $g := \gcd(h d, q)$, $g \mid a$ gives $\le 2\eta_0 q/g$ values of $a$, each lifting to $\le g$ values of $r$, total $\le 2\eta_0 q$.
\item \emph{Angle B ($\gamma = (2 m_0 + d)/q$):} Multiplying $h(2 m_0 + d) \equiv a \pmod q$ by $(r - 1)$ yields $(a - h d) r \equiv a + h d \pmod q$. Since $2 M D < q$, $a = h d$ is impossible (else $2 h d \equiv 0 \pmod q$); putting $g := \gcd(a - h d, q) \mid 2 h d$ ($\le \tau(q)$ choices, $g \le 2 M D$), $a \equiv h d \pmod g$ has $\le 1 + 2\eta_0 q/g$ choices, each yielding $\le g$ values of $r$, total $\le \tau(q)(2 M D + 2\eta_0 q)$.
\item \emph{Angle C ($\gamma = m_0(r^{-1} + 1)/q$):} Lemma~\ref{lem:mod16-quadratic} gives $\ll 4^{\omega(q)}\tau(q)^2(\eta_0 q + M D)$ bad values of $r$.
\item \emph{All remaining angles in $\Gamma_s(2, 1, \sigma_0)$:} Some index $i \ge 3$ appears in $\gamma = m_{21}^{\sigma_0}(s_i s_j^{-1} - \sigma)/q$ (or with $s_j s_i^{-1}$). Fixing all coordinates except $s_i$ (so $m_{21}^{\sigma_0}$ is fixed), $s_i$ (or $s_i^{-1}$) satisfies $h c_0 s_i \equiv c_1 + a \pmod q$ with $\gcd(c_0, q) = 1$ and $|a| < \eta_0 q$. Putting $g := \gcd(h, q) \le M$, at most $1 + 2\eta_0 q/g$ values of $a$ lift to $\le g$ values of $s_i$, total $\le M + 2\eta_0 q$.
\end{itemize}
Summing over $d, h$ and $O(n^2)$ angles yields density $\ll_{n, \eta} q^{-1 + \alpha + 2\kappa + \eta}$ (absorbed into $q^{-1 + 4\alpha + 6\kappa + \eta}$).

\smallskip
\noindent\textbf{4. Ratio degeneracies $\mathcal{B}_{\mathrm{G3a}}(q)$.} Fix distinct $(i_1, j_1, \sigma_1) \neq (i_2, j_2, \sigma_2) \in R$ and non-tautological $(d_1, d_2, u_1, u_2, C_3)$ with $d_1, d_2 \mid q$ ($1 \le d_1, d_2 \le D$), $1 \le |u_1|, |u_2| \le U = M q^{\alpha + 2\kappa}$, and $C_3 \in \{0, \pm 2 d_1 d_2\}$. Put $C_1 := d_2 u_1$, $C_2 := -d_1 u_2$, and $E_0 := C_3 + C_1 \sigma_1 + C_2 \sigma_2$; then $1 \le |C_1|, |C_2| \le D U = M q^{2\alpha + 2\kappa}$, $|E_0| \le 5 D U < q$ (since $6 D U < q$), and the congruence reads $C_1 x_{i_1 j_1} + C_2 x_{i_2 j_2} \equiv E_0 \pmod q$. There are $\le 12 \tau(q)^2 U^2 \ll \tau(q)^2 M^2 q^{2\alpha + 4\kappa}$ parameter tuples.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Case 4a ($(i_1, j_1) = (i_2, j_2)$, $\sigma_2 = -\sigma_1$):} $(C_1 + C_2) x_{i_1 j_1} \equiv E_0 \pmod q$. If $C_1 + C_2 = 0$, then $|E_0| < q$ forces $E_0 = 0$, the excluded tautology. Otherwise $\gcd(C_1 + C_2, q) \le 2 D U$ gives $\le 2 D U$ solutions, total density $\ll \tau(q)^2 U^2 \cdot D U/\phi(q) \ll_{n, \eta} q^{-1 + 4\alpha + 6\kappa + \eta}$.
\item \emph{Case 4b ($\{i_1, j_1\} \neq \{i_2, j_2\}$):} Some index $k$ appears in only one pair (say $k \in \{i_1, j_1\}$); fixing all other coordinates, $s_k$ (or $s_k^{-1}$) satisfies a linear congruence whose leading coefficient has gcd $\le D U$ with $q$, giving $\le D U$ solutions and total density $\ll_{n, \eta} q^{-1 + 4\alpha + 6\kappa + \eta}$.
\item \emph{Case 4c (Reciprocal pair $(i_2, j_2) = (j_1, i_1)$):} Writing $x := x_{i_1 j_1}$, we get $C_1 x^2 - E_0 x + C_2 \equiv 0 \pmod q$. Put $g := \gcd(C_1, E_0, C_2, q) \le D U$, $q' := q/g$, $c_1 := C_1/g$, $e_0 := E_0/g$, $c_2 := C_2/g$, and $\Delta := e_0^2 - 4 c_1 c_2 = (E_0^2 - 4 C_1 C_2)/g^2$. At each prime power $p^v \parallel q'$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=1pt]
\item If $p \mid c_1$ and $p \mid e_0$, then $p \nmid c_2$ gives $0$ roots; if $p \mid c_1$ and $p \nmid e_0$, Hensel gives $\le 1$ root.
\item If $p \nmid c_1$ is odd, $(2 c_1 x - e_0)^2 \equiv \Delta \pmod{p^v}$ yields at most $2 p^{t_p}$ roots, where $t_p := \min\bigl(\lfloor v/2 \rfloor,\, \lfloor v_p(\Delta)/2 \rfloor\bigr)$.
\item For $p = 2 \nmid c_1$: if $2 \nmid e_0$, Hensel gives $\le 2$ roots; if $2 \mid e_0$, dividing $4 c_1(c_1 x^2 - e_0 x + c_2) \equiv 0 \pmod{4 \cdot 2^v}$ by $4$ gives $(c_1 x - e_0/2)^2 \equiv \Delta/4 \pmod{2^v}$, with at most $4 \cdot 2^{t_2}$ roots.
\end{enumerate}
Put $h_{\mathrm{sq}} := \prod_{p \mid q',\, p \nmid c_1} p^{t_p}$; by CRT there are $\le 4 \cdot 2^{\omega(q')} h_{\mathrm{sq}}$ roots mod $q'$, lifting to $\le 4 \cdot 2^{\omega(q)} g h_{\mathrm{sq}}$ roots mod $q$.
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Subcase $\Delta = 0$ ($E_0^2 = 4 C_1 C_2 = -4 d_1 d_2 u_1 u_2$):} Fix $d_1, d_2 \mid q$ ($\le \tau(q)^2$ choices) and let $s_0$ be the squarefree part of $d_1 d_2$ (note $s_0 \mid q$, so $\tau(s_0) \le \tau(q)$). Since $C_1 C_2 > 0$ is a square, $s_0 |u_1||u_2|$ is a square; writing $|u_1| = r_1 a^2$ ($r_1$ squarefree) forces $|u_2| = r_2 b^2$ with $r_2 := s_0 r_1 / \gcd(s_0, r_1)^2$. Summing over squarefree $r_1 \le U$ gives at most
\[
4 \sum_{\substack{r_1 \le U \\ r_1\text{ sqfree}}} \sqrt{\frac{U}{r_1}} \sqrt{\frac{U}{r_2}}
= \frac{4 U}{\sqrt{s_0}} \sum_{t \mid s_0} t \sum_{\substack{r_1 \le U,\; r_1\text{ sqfree} \\ \gcd(r_1, s_0) = t}} \frac{1}{r_1}
\;\le\; \frac{4\tau(s_0)}{\sqrt{s_0}} U(1 + \log U)
\;\ll\; \tau(q) U \log q
\]
pairs $(u_1, u_2)$ (writing $r_1 = t r'_1$ so the factor $t$ cancels in the inner harmonic sum, and yielding $\le 2$ values of $E_0 = \pm 2\sqrt{C_1 C_2}$, hence $\le 2$ values of $C_3$, per pair). Using $h_{\mathrm{sq}} \le \sqrt{q'} = \sqrt{q/g} \implies g h_{\mathrm{sq}} \le \sqrt{q D U}$ yields total density
\[
\ll\; \frac{2^{\omega(q)}\tau(q)^3 U (\log q) \sqrt{q D U}}{\phi(q)} \;\ll_{n, \eta}\; q^{-\frac{1}{2} + 2\alpha + 3\kappa + \eta}.
\]
\item \emph{Subcase $\Delta \neq 0$:} Since $h_{\mathrm{sq}}^2 \mid \Delta = (E_0^2 - 4 C_1 C_2)/g^2 \neq 0$, the factor $g$ cancels identically:
\[
g h_{\mathrm{sq}} \;\le\; g\sqrt{|\Delta|} \;=\; \sqrt{|E_0^2 - 4 C_1 C_2|} \;\le\; 7 D U = 7 M q^{2\alpha + 2\kappa}.
\]
Multiplying by $4 \cdot 2^{\omega(q)}$ and by $\ll \tau(q)^2 M^2 q^{2\alpha + 4\kappa}$ tuples gives total density $\ll_{n, \eta} q^{-1 + 4\alpha + 6\kappa + \eta}$.
\end{itemize}
\end{itemize}

\smallskip
\noindent\textbf{5. Monomial degeneracies $\mathcal{B}_{\mathrm{G3b}}(q)$.} Any nontrivial congruence $\prod_{k = 1}^n s_k^{e_k} \equiv \pm 1 \pmod q$ ($e_k \in \{-3, \dots, 3\}$ not all $0$) has some $|e_k| \in \{1, 2, 3\}$; fixing all other coordinates, $s_k^{|e_k|} \equiv u \pmod q$ in $(\Z/q\Z)^\times$ has at most $2 \cdot 3^{\omega(q)}$ solutions, giving density $\ll_{n, \eta} q^{-1 + \eta}$.

\smallskip
\noindent\textbf{6. Inversion cofactor proximity $\mathcal{B}_{\mathrm{G3c}}(q)$.} Fix a divisor $e \mid q$ with $1 \le e \le E = q^{\kappa/2}$ ($\le \tau(q)$ choices) and $\tau \in \mathcal{F} \setminus \{\tau_*\}$ ($\le 2 \cdot 4^{n - 2}$ choices):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item If $\tau$ comes from $P_s(k)$: $\omega_\tau = m\theta_0 + \sum_{i \in S} \nu_i \alpha_{i, 1}$ with $|m| \le (n - 2) - |S|$. Since $\tau \neq \tau_*$, we cannot have both $S = \{3, \dots, n\}$ and all $\nu_i = +1$ (as $|S| = n - 2$ forces $m = 0$). Hence some $i \ge 3$ appears linearly in $\omega_\tau - \omega_*$ with coefficient $c_i m_0 s_1^{-1}$ ($c_i \in \{-1, -2\}$). Fixing all coordinates except $s_i$ (so $m_0$ is fixed), $e c_i m_0 s_1^{-1} s_i \equiv \text{const} + a \pmod q$ ($|a| < q^{1/4}$) has $\gcd(e c_i, q) \le 2 e$, yielding $\le 2 e + 2 q^{1/4} \ll q^{1/4}$ bad values of $s_i$ (density $\ll_{n, \eta} q^{-3/4 + \eta}$).
\item If $\tau$ comes from $P_{s^{-1}}(k)$ with $S \subsetneq \{3, \dots, n\}$: any $i \in \{3, \dots, n\} \setminus S$ appears linearly with coefficient $-m_0 s_1^{-1}$, giving $\le e + 2 q^{1/4} \ll q^{1/4}$ bad values of $s_i$ (density $\ll_{n, \eta} q^{-3/4 + \eta}$).
\item If $\tau$ comes from $P_{s^{-1}}(k)$ with $S = \{3, \dots, n\}$: fixing $s_1, s_2, s_4, \dots, s_n$ (so $m_0$ is fixed), the congruence $e m_0(\nu_3 s_2 s_3^{-1} - s_1^{-1} s_3 + C_0) \equiv a \pmod q$ ($|a| < q^{1/4}$) forces $e \mid a$. Setting $q' := q/e$ and $a' := a/e$ ($|a'| < q^{1/4}/e$), canceling $m_0 \in (\Z/q'\Z)^\times$, and multiplying by $-s_1 s_3$ gives the monic quadratic
\[
s_3^2 - (C_0 s_1 - a' m_0^{-1} s_1) s_3 - \nu_3 s_1 s_2 \equiv 0 \pmod{q'}.
\]
At every prime power $p^v \parallel q'$, any monic quadratic $y^2 + B_0 y + C_0' \equiv 0 \pmod{p^v}$ has at most $4 p^{\lfloor v/2 \rfloor}$ roots (for odd $p$, $(2y + B_0)^2 \equiv B_0^2 - 4 C_0'$ gives $\le 2 p^{\lfloor v/2 \rfloor}$; for $p = 2$, odd $B_0$ gives $\le 2$ roots by Hensel and even $B_0$ gives $(y + B_0/2)^2 \equiv (B_0/2)^2 - C_0'$ with $\le 4 \cdot 2^{\lfloor v/2 \rfloor}$ roots). By CRT, there are $\le 4 \cdot 2^{\omega(q')}\sqrt{q'}$ roots mod $q'$, lifting to $\le 4 \cdot 2^{\omega(q)}\sqrt{q e}$ roots mod $q$ per $a'$. Multiplying by $1 + 2 q^{1/4}/e$ choices of $a'$ yields $\le 4 \cdot 2^{\omega(q)}(\sqrt{q e} + 2 q^{3/4}/\sqrt{e}) \ll 2^{\omega(q)} q^{3/4}$ bad values of $s_3$ (since $e \le q^{\kappa/2} \ll q^{1/2}$), hence density $\ll_{n, \eta} q^{-1/4 + \eta}$.
\end{itemize}
Combining all six estimates establishes \eqref{eq:bad-density}.
\end{proof}

\begin{remark}[Compatibility with known infinite isospectral families]\label{rem:lmr-family}
The classical infinite families of non-isometric isospectral lens spaces in fixed dimension sit transparently inside the excluded sets above. For example, in the Lauret--Miatello--Rossetti family of composite order $q = r^2 t$~\cite[\S 6]{LMR16}, coordinates such as $1$ and $1 \pm r t$ satisfy $\gcd((1 \pm r t) - 1, q) = r t \ge \sqrt{q} > q^\alpha$, placing every representative inside the large-gcd exceptional set $\mathcal{B}_{\mathrm{G1}}(q)$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:main-density}}

\begin{proof}[Proof of Theorem~\ref{thm:main-density}]
Fix $n \ge 3$ and $\delta > 0$. Since $0 \le 1 - \mathcal{U}_n(x) \le 1$ and $x \ge 2$, the case $\delta \ge 1/6$ holds trivially with $C_{n, \delta} = 1$, so assume $\delta \in (0, 1/6)$. Set $\kappa := \delta/3$, $\alpha := \frac{1}{6} - 2\kappa > 0$ (noting $\alpha + 2\kappa = \frac{1}{6} < \frac{1}{5}$), $\eta := \delta/6$, and $\theta := \frac{1}{6} - \delta \in (0, 1/6)$. Checking the four exponents in \eqref{eq:bad-density}:
\begin{align*}
-\alpha + \eta &= -\tfrac{1}{6} + \tfrac{5}{6}\delta < -\theta, &
-\tfrac{1}{2} + 2\alpha + 3\kappa + \eta &= -\tfrac{1}{6} - \tfrac{1}{6}\delta < -\theta, \\
-1 + 4\alpha + 6\kappa + \eta &= -\tfrac{1}{3} - \tfrac{1}{2}\delta < -\theta, &
-\tfrac{1}{4} + \eta &< -\tfrac{1}{6} < -\theta.
\end{align*}
Theorem~\ref{thm:bad-density} therefore provides a constant $A_{n, \delta} > 0$ such that $|\Omega(n, q) \setminus \mathcal{G}_n(q)| \le A_{n, \delta}\, q^{-\theta} \phi(q)^n$ for every $q \ge q_2(n, \kappa)$. For each $q \ge q_2(n, \kappa)$, define the $H_{n, q}$-invariant bad core
\[
\widetilde{\mathcal{B}}(q) := \bigcap_{g \in H_{n, q}} g \cdot \bigl(\Omega(n, q) \setminus \mathcal{G}_n(q)\bigr)
= \bigl\{s \in \Omega(n, q) : (H_{n, q} \cdot s) \cap \mathcal{G}_n(q) = \emptyset\bigr\}
\;\subseteq\; \Omega(n, q) \setminus \mathcal{G}_n(q).
\]
By Theorem~\ref{thm:reconstruction}, every non-unique isometry class $[s] \in \lens(n, q) \setminus \unique(n, q)$ lies in $\overline{\widetilde{\mathcal{B}}}(q)$, and $|\widetilde{\mathcal{B}}(q)| \le A_{n, \delta}\, q^{-\theta} \phi(q)^n$.

Let $x \ge \max(100, n, q_2(n, \kappa))$ and $N := \lfloor x \rfloor \ge n$. Because $t \mapsto t^{n - 1 - \theta}$ is increasing on $[0, \infty)$ ($n - 1 - \theta > 1$),
\[
\sum_{q = 1}^{N} q^{n - 1 - \theta}
\;\le\; N^{n - 1 - \theta} + \int_0^N t^{n - 1 - \theta}\,dt
= N^{n - 1 - \theta} + \frac{N^{n - \theta}}{n - \theta}
\;\le\; \frac{2}{n - \theta}\, x^{n - \theta},
\]
using $N^{n - 1 - \theta} \le \frac{N^{n - \theta}}{n} < \frac{N^{n - \theta}}{n - \theta}$ for $N \ge n$. Applying Lemma~\ref{lem:orbit-denom}(1) to $\widetilde{\mathcal{B}}(q)$ over $q_2(n, \kappa) \le q \le x$ and bounding $1 \le q < q_2(n, \kappa)$ by $B_{n, \delta} := \sum_{q < q_2(n, \kappa)} \#\lens(n, q)$ yields
\begin{align*}
\sum_{q \le x} \#\bigl(\lens(n, q) \setminus \unique(n, q)\bigr)
&\le B_{n, \delta} + \sum_{q_2(n, \kappa) \le q \le x} \left(A_{n, \delta}\, q^{-\theta} \frac{\phi(q)^{n - 1}}{2^{n - 1} n!} + 2^n n! \phi(q)^{n - 2}\right) \\
&\le B_{n, \delta} + \frac{2 A_{n, \delta}}{(n - \theta) 2^{n - 1} n!}\, x^{n - \theta} + 2^n n!\, x^{n - 1}.
\end{align*}
Dividing by $\sum_{q \le x} \#\lens(n, q) \ge \frac{1}{8^{n - 1} n!}\, x^n$ (Lemma~\ref{lem:orbit-denom}(2)) yields $1 - \mathcal{U}_n(x) \le C_{n, \delta}\, x^{-\theta} = C_{n, \delta}\, x^{-1/6 + \delta}$ for all $x \ge \max(100, n, q_2(n, \kappa))$, and enlarging $C_{n, \delta}$ covers all $x \ge 2$. Specializing $\delta = \frac{1}{42}$ gives $1 - \mathcal{U}_n(x) \le C_n\, x^{-1/7}$. Finally, $\lim_{x \to \infty} \mathcal{U}_n(x) = 1$ holds for $n = 1, 2$ by~\cite{IY79,Yamamoto80} and for all $n \ge 3$ by \eqref{eq:power-saving}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main-density} and~\ref{thm:small-totient} place positively curved lens spaces alongside flat tori and compact hyperbolic surfaces: despite the existence of non-isometric isospectral pairs in every odd dimension $2n - 1 \ge 5$, generic spectral rigidity holds across all dimensions with a dimension-independent power saving, and the low-totient regime $\phi(q) \le 8$ separates cleanly into sixteen all-dimension rigid orders (extending~\cite[Proposition~3.1]{AL26} to $q \in \{15, 24, 30\}$) and two sharp failures at $q \in \{16, 20\}$. Several natural questions emerge from this picture.

Motivated by the rapid empirical decay in~\cite[Table~3]{LL24} (Figure~\ref{fig:decay-plot}) and the structure of known composite-order isospectral families~\cite[\S 6]{LMR16}, we suspect the true decay exponent is substantially larger than $1/6$:

\begin{conjecture}[Sharp power-saving exponent]\label{conj:exponent}
For every integer $n \ge 3$, define the optimal decay exponent
\[
\theta_n := \sup\bigl\{\theta > 0 : 1 - \mathcal{U}_n(x) \ll_n x^{-\theta}\bigr\}.
\]
Theorem~\ref{thm:main-density} establishes $\theta_n \ge \frac{1}{6}$ uniformly in $n$. We conjecture that $\theta_3 \ge 1$ and that $\theta_n$ grows strictly with $n$ (in particular, $\theta_n \ge 1$ for every $n \ge 3$).
\end{conjecture}

The bottleneck $1/6$ in our proof comes from balancing the large-gcd exclusion \textup{(G1)} (density $q^{-\alpha}$) against the zero-discriminant reciprocal congruence in Case~4c of \textup{(G3a)} (density $q^{-1/2 + 2\alpha + 3\kappa}$). Sharper bounds on simultaneous small-ratio congruences, or replacing the single-prime spike with a multi-prime resonance test, may well push the provable exponent closer to $1/2$ or beyond. On the other hand, the $q = r^2 t$ congruence-lattice families of~\cite[\S 6]{LMR16} already show that $1 - \mathcal{U}_n(x)$ cannot decay faster than polynomially in $x$ (yielding $\theta_n \le n/2$).

Two further questions remain open. First, in fixed dimension $5$ ($n = 3$), non-isometric isospectral lens spaces occur for the small primes $q \in \{11, 13, 17, 19\}$ (\cite[Tables~1--2]{LL24}), whereas composite prime powers $q = r^2$ eventually admit $5$-dimensional isospectral twins (such as $q = 49, 64$ and higher powers like $q = 5^4 = 625$ and $q = 3^6 = 729$ via the $q = r^2$ shift construction of~\cite[\S 6]{LMR16}); it remains open whether $\unique(3, q) = \lens(3, q)$ holds for every sufficiently large prime $q$ (or indeed every prime $q \ge 23$). Second, beyond $\phi(q) \le 8$, it remains open whether any quotient order $q$ with $\phi(q) > 8$ is all-dimension spectrally rigid at all---that is, whether the sixteen orders of Theorem~\ref{thm:small-totient} already form the complete list. Indeed, every order with $\phi(q) \in \{10, 12\}$ admits non-isometric isospectral lens spaces: $q \in \{11, 22, 13, 26, 28\}$ fail already at $n = 3$, $q \in \{21, 42\}$ fail at $n = 4$ (for instance $L(42; 1, 5, 11, 13) \cong_{\mathrm{spec}} L(42; 1, 5, 11, 17)$), and $q = 36$ fails at $n = 7$ via $L(36; 1, 1, 5, 5, 7, 7, 11) \cong_{\mathrm{spec}} L(36; 1, 1, 5, 5, 7, 7, 13)$. Equally inviting is determining the exact largest volume of isospectral $(2n-1)$-dimensional spherical space forms in the remaining dimensions (namely $n = 6$ and $n \equiv 0, 4 \pmod 5$) not covered by~\cite[Theorem~1.5]{AL26}, where~\cite[Table~2]{LL24} suggests that $q = 13$ and $q = 16$ govern the largest-volume pairs across broad congruence progressions.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}